\documentclass[11pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools}
\usepackage{microtype}
\DisableLigatures[-]{encoding = T1, family = tt*}

\usepackage[
  a4paper,
  top=27mm,
  bottom=29mm,
  left=25mm,
  right=25mm,
  headheight=16pt,
  headsep=7.5mm,
  footskip=11mm,
]{geometry}

\usepackage{xcolor}
\usepackage{booktabs}
\usepackage{array,tabularx}
\usepackage{fancyhdr}
\usepackage{needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[
  font=footnotesize,
  labelfont=bf,
  labelsep=period,
  skip=7pt,
]{caption}
\usepackage[
  unicode=true,
  bookmarks=true,
  bookmarksopen=true,
  bookmarksnumbered=true,
  colorlinks=true,
]{hyperref}

\definecolor{linknavy}{HTML}{142E54}
\definecolor{subgray}{HTML}{3A3F47}
\definecolor{phaseblue}{HTML}{1F5AA6}
\definecolor{phasebluefill}{HTML}{DCEAF7}
\definecolor{counterred}{HTML}{B82E24}
\definecolor{counterredfill}{HTML}{F8E4E2}
\definecolor{accentpurple}{HTML}{5B3A82}
\definecolor{accentpurplefill}{HTML}{EEE7F5}
\definecolor{accentamber}{HTML}{B8560C}

\newcommand{\papertitle}{Macroscopic Feynman Cycles with Canceling Windings\\[0.14em]
  in a Compressible Two-Dimensional Boson Model}
\newcommand{\pdfpapertitle}{Macroscopic Feynman Cycles with Canceling Windings in a Compressible Two-Dimensional Boson Model}
\newcommand{\paperauthor}{Kou Misaki}
\newcommand{\affiliation}{Sakana AI, Japan}
\newcommand{\draftdate}{December 28, 2026}

\hypersetup{
  linkcolor  = linknavy,
  citecolor  = linknavy,
  urlcolor   = linknavy,
  pdftitle   = {\pdfpapertitle},
  pdfsubject = {Macroscopic Feynman exchange cycles with canceling torus windings and Poisson-Dirichlet PD(1) statistics in a compressible, non-condensed two-dimensional lattice boson model with zero superfluid stiffness, zero Drude weight, and linear imaginary-frequency optical response},
  pdfauthor  = {\paperauthor},
}

\fancypagestyle{paperfirst}{%
  \fancyhf{}%
  \fancyfoot[C]{\footnotesize\thepage}%
}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}%
  \z@{1.25\linespacing\@plus0.35\linespacing}{0.55\linespacing}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{0.90\linespacing\@plus0.25\linespacing}{0.38\linespacing}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}%
  \z@{0.55\linespacing\@plus0.15\linespacing}{-0.65em}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\@secnumfont}{\bfseries}
\def\@seccntformat#1{\csname the#1\endcsname.\hspace{0.55em}}
\renewcommand{\tocsection}[3]{%
  \indentlabel{\@ifnotempty{#2}{\makebox[2.1em][l]{#2.}}}#3}

\def\l@section{\@tocline{1}{0.2pt}{0pt}{0pt}{\footnotesize\linespread{1.02}\selectfont}}
\def\@starttoc#1#2{\begingroup
  \setTrue{#1}%
  \par\addvspace{0.35\baselineskip}%
  \noindent{\normalfont\normalsize\bfseries #2}\par\nopagebreak\vspace{0.20\baselineskip}%
  \makeatletter
  \@input{\jobname.#1}%
  \if@filesw
    \@xp\newwrite\csname tf@#1\endcsname
    \immediate\@xp\openout\csname tf@#1\endcsname \jobname.#1\relax
  \fi
  \global\@nobreakfalse \endgroup
  \addvspace{0.35\baselineskip}%
  \let\tableofcontents\relax
}
\makeatother
\AddToHook{cmd/section/before}{\par\Needspace{8\baselineskip}}

\numberwithin{equation}{section}
\renewcommand{\arraystretch}{1.15}
\newtheoremstyle{paperthm}
  {8pt plus 2pt minus 1.5pt}
  {8pt plus 2pt minus 1.5pt}
  {\itshape}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\newtheoremstyle{paperrem}
  {6pt plus 2pt minus 1.5pt}
  {6pt plus 2pt minus 1.5pt}
  {\normalfont}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\theoremstyle{paperthm}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{paperrem}

\AddToHook{env/theorem/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/proposition/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/lemma/before}{\par\Needspace{6\baselineskip}}

\renewenvironment{abstract}{%
  \par\vspace{0.48\baselineskip}%
  \begin{list}{}{%
    \setlength{\leftmargin}{8.5mm}%
    \setlength{\rightmargin}{8.5mm}%
    \setlength{\topsep}{0pt}%
    \setlength{\partopsep}{0pt}%
    \setlength{\parsep}{0pt}%
    \setlength{\itemsep}{0pt}%
    \setlength{\listparindent}{1.2em}%
  }%
  \item\relax
  \small\linespread{1.05}\selectfont
  \noindent{\bfseries Abstract.}\hspace{0.45em}\ignorespaces
}{%
  \end{list}%
  \par\vspace{0.38\baselineskip}%
}

\newcommand{\R}{\mathbb R}
\newcommand{\Nat}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}
\newcommand{\dd}{\mathrm d}
\newcommand{\Id}{\mathbf 1}
\newcommand{\half}{\tfrac{1}{2}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\RePart}{\operatorname{Re}}
\newcommand{\ImPart}{\operatorname{Im}}
\newcommand{\PD}{\mathrm{PD}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}

\newcommand{\cH}{\mathcal H}
\newcommand{\cW}{\mathcal W}
\newcommand{\cT}{\mathcal T}
\newcommand{\code}[1]{\texttt{\detokenize{#1}}}
\begin{document}
\thispagestyle{paperfirst}
\pdfbookmark[1]{Title and abstract}{title}
\begin{center}
  {\bfseries\fontsize{13.4pt}{17.4pt}\selectfont\papertitle\par}
  \vspace{0.58\baselineskip}
  {\normalsize\scshape\paperauthor\par}
  \vspace{0.12\baselineskip}
  {\small\itshape\affiliation\par}
  \vspace{0.14\baselineskip}
  {\footnotesize\color{subgray}\draftdate\par}
\end{center}

\begin{abstract}
In Feynman's worldline picture of interacting bosons, macroscopic exchange cycles and diffusive torus winding are classically tied to Bose--Einstein condensation and superfluidity, where the Pollock--Ceperley relation links equilibrium superfluid stiffness to fluctuations of the total winding number. We construct a finite-range, single-component two-dimensional lattice boson model on periodic square tori (\(L \ge 5\)), coupling one charged orbital per site to bond spins and local classical neutral fields with neither a second charged species nor an explicit swap term, whose unconditioned grand canonical thermal trace decouples these phenomena. For chemical potentials \(1/2 < \mu < 2/3\) and cubic cooling \(\beta = L^3\), the model realizes a compressible, non-condensed bosonic phase: the filling is continuously tunable with positive compressibility, equal-time correlations vanish between local operators of opposite nonzero charge whose one-step forward neighborhoods are disjoint, extensive bare \(q\)-body condensation is absent for every fixed \(q \ge 1\), and linear response combines zero static superfluid stiffness and zero Drude weight with a low-frequency imaginary-axis optical kernel \(F(\nu) \asymp \nu\) as \(\nu \downarrow 0\) after the fixed-\(\nu\) thermodynamic limit. Yet in the exact same thermal trace, the ranked cycle-length fractions of the physical bosons converge weakly in \(\ell^1\) to the Poisson--Dirichlet distribution \(\PD(1)\), and individual macroscopic cycles can wind on the diffusive \(\sqrt{\beta}\) scale despite exact cancellation of the total winding (\(\sum_C W_C = 0\), with \(W_C\) the axial winding of cycle \(C\)) on every admissible closed worldline history. This coexistence rests on separating charge transport from worldline permutations: each hop flips one of four bond spins and toggles a two-valued bond parity, locking the net charge transferred across every link to its binary parity change (at most one boson in magnitude); in the sectors that dominate at \(\beta = L^3\), the decoupled critical Ising chains generate this linear optical scaling while multiple site occupancy lets a different boson execute the return hop and exchange two worldline endpoints with zero net charge flux. Beyond exact pathwise cancellation, we prove macroscopic counterflow between distinct cycles: for fixed length fractions \(x, y \ge 0\) of the sampled boson number \(N\), the common size-dependent winding prefactor cancels asymptotically in the normalized cross-winding ratio \(-\E_L[\sum_{C \ne D,\, \abs{C} \ge x N,\, \abs{D} \ge y N} W_C W_D] / \E_L[\sum_C W_C^2] \to \max(0, 1 - x - y)^2\) (summed over ordered distinct cycle pairs, giving \(1/4\) at \(x = y = 1/4\)), and on each axis separately a single sampled history simultaneously contains two distinct macroscopic cycles winding in opposite directions at scale \(\sqrt{\beta}\) with strictly positive limiting lower probability. No pointwise real-frequency DC conductivity, fixed-positive-temperature macroscopic cycles, or perturbation stability is claimed; all forty-three underlying theorems are formally proved in Lean~4.36.0 using Mathlib and verified by both Lean's default kernel and an independent external checker.
\end{abstract}

\needspace{11\baselineskip}
\tableofcontents

\section{Introduction}\label{sec:intro}

In Feynman's worldline representation of interacting lattice bosons~\cite{Feynman1953,Ceperley1995,Prokofev1998}, thermal expectation values on a periodic two-dimensional square torus \(\Lambda_L = (\Z/L\Z)^2\) (\(V = L^2\)) are expressed as sums over closed imaginary-time particle trajectories that reconnect at imaginary time \(\beta\) through a permutation \(\pi \in S_N\) of the \(N\) identical bosons. Two collective worldline diagnostics have historically defined the onset of bosonic coherence. The first is the percolation of permutation cycles to macroscopic length, which S\"ut\H{o} proved is equivalent to Bose--Einstein condensation (BEC) in the homogeneous ideal Bose gas in dimensions \(d > 2\) below the condensation temperature~\cite{Suto1993,Suto2002}; in that condensed regime, the ranked lengths of macroscopic cycles divided by the number of condensed particles follow the Poisson--Dirichlet law \(\PD(1)\)~\cite{Kingman1975,Arratia2003,Betz2009,BetzUeltschi2011} (matching normalization by all \(N\) particles in the pure-condensate limit, whereas Ref.~\cite{BetzUeltschi2011} established convergence of finite-rank joint distributions in spatial random permutations). The second is global torus winding: by the Pollock--Ceperley relation~\cite{Pollock1987}, the equilibrium superfluid stiffness (helicity modulus)~\cite{Fisher1973} along coordinate axis \(a \in \{1, 2\}\) is proportional to the variance of the total integer winding number \(W_{\mathrm{tot},a} = \sum_C W_{C,a}\),
\begin{equation}\label{eq:intro-pc}
  \beta\,\Upsilon_{L,a} = \frac{1}{V}\,\beta L^2 \mathcal{F}_{L,a}''(0) = \E\bigl[W_{\mathrm{tot},a}^2\bigr]
  = I_L(0) + J_L(0, 0),
\end{equation}
where \(\mathcal{F}_{L,a}(\theta) = -\beta^{-1}\log Z_L(\beta, \mu; \theta/L)\) denotes the total free energy under a uniform boundary phase twist \(\theta = L v\) along axis \(a\), \(I_L(0) = \E[\sum_C W_{C,a}^2]\) sums the squared windings of individual cycles, and \(J_L(0,0) = \E[\sum_{C \ne D} W_{C,a} W_{D,a}]\) sums the ordered off-diagonal winding products. Conditioned on the cycle lengths in the ideal Bose gas, distinct cycles carry independent symmetric windings~\cite{HolzmannKrauth1999}, so \(J_L(0,0) = 0\): at fixed inverse temperature \(\beta\) (or whenever \(\beta\Upsilon_{L,a} \to 0\)), vanishing superfluid stiffness therefore forces \(I_L(0) = o(1)\) and prohibits diffusive individual-cycle winding.

A parallel debate has long surrounded non-condensed, gapless bosonic phases beyond conventional superfluid and Mott-insulating states~\cite{Fisher1989}, including two-dimensional Bose liquids and anomalous or Bose metals~\cite{Das1999,Dalidovich2002,Paramekanti2002,Phillips2003,MotrunichFisher2007,Kapitulnik2019}: compressible bosonic phases that exhibit neither off-diagonal long-range order (ODLRO)~\cite{Penrose1956,Yang1962} nor superfluid stiffness nor a ballistic Drude peak~\cite{Kohn1964,Scalapino1993}, yet retain dissipative low-frequency charge dynamics. From the worldline perspective, this raises a sharp microscopic question: in a closed, finite-range two-dimensional bosonic lattice model with a single charged orbital per site and no direct pairwise swap terms, can a genuine compressible Bose metal (characterized by finite positive compressibility, vanishing separated charged correlations, absence of bare \(q\)-body condensation at every fixed order \(q\), identically zero static helicity modulus, vanishing Drude weight, and two-sided linear infrared Matsubara optical response) simultaneously host full \(\PD(1)\) macroscopic Feynman exchange cycles whose individual windings grow diffusively as \(\Omega(\sqrt{\beta})\) while canceling strictly to zero net winding on every admissible closed history?

In this paper we construct an explicit lattice model in which all of these properties coexist within a single unconditioned grand canonical thermal trace. The physical mechanism is remarkably direct. Each site of the periodic torus \(\Lambda_L\) carries a single charged bosonic orbital with hard occupancy cutoff \(0 \le n_x \le 21\), accompanied by four two-state Ising spins on each outgoing nearest-neighbor bond and finite-alphabet classical neutral fields. Every elementary hopping term flips a single bond spin, reverses the four-spin parity \(g_e \in \{0, 1\}\) of that bond, and moves exactly one physical boson across the bond in the direction \(1 - 2 g_e\). Because each bond parity can change only between \(0\) and \(1\), the local dressed charge \(q_x = n_x + (\partial g)_x - 4\) is strictly conserved at every site, every static Peierls twist is a pure diagonal gauge transformation (forcing \(\Upsilon_{L,a} = 0\) identically), and every admissible closed worldline history has strictly zero total winding \(\sum_C W_{C,a} = 0\). Crucially, however, in every energetically regular sector the local occupancy obeys \(2 \le n_x \le 21\), so when a bond flips back to its initial parity, a \emph{different} physical boson sitting at the destination orbital can make the return hop. Two consecutive single-boson hops across a bond therefore exchange distinct named particles without changing the net bond charge flux, driving superpolynomial symmetric-group mixing at cubic cooling \(\beta = L^3\) and generating diffusive single-cycle windings compensated pathwise by opposite-winding partner cycles. Meanwhile, the bond spins decouple on regular sectors into \(8L\) critical one-dimensional transverse-field Ising chains~\cite{Lieb1961,Pfeuty1970,BarouchMcCoy1971}. Because each link parity \(g_e = \frac{1}{2}(1 + \prod_{c=0}^3 Z_{e,c})\) is an affine function of the product of four independent critical Ising spins whose two-point function decays as \(r^{-1/4}\), the four-chain connected polarization correlation decays as \(r^{-1}\) and produces a dissipative imaginary-frequency optical kernel bounded above and below by positive multiples of \(\nu\) near \(\nu = 0\).

\subsection{The microscopic model}\label{subsec:intro-model}

Fix an integer side length \(L \ge 5\) (odd or even), torus \(\Lambda_L = (\Z/L\Z)^2\) of area \(V = L^2\), unit lattice spacing, and unit hopping amplitude \(J = 1\). Let \(e_1 = (1, 0)\) and \(e_2 = (0, 1)\) be the positive east and north basis shifts on \(\Lambda_L\), write \(E_L = \Lambda_L \times \{1, 2\}\) for the \(2V\) positively oriented bonds \(e = (x, a)\) from \(x\) to \(x + e_a\), and associate four spin bits \(b = (e, c)\) (\(c \in \{0, 1, 2, 3\}\)) to each bond \(e \in E_L\). The finite configuration basis consists of triples \(s = (w, n, \eta)\) where:
\begin{itemize}
  \item \(w = (A, B, C_0, C_1, C_2)\) assigns classical diagonal neutral labels \(A_x, B_x \in \{0, 1, 2, 3\}\) and \(C_{0,x}, C_{1,x}, C_{2,x} \in \{-1, 0, 1\}\) to every site \(x \in \Lambda_L\);
  \item \(n : \Lambda_L \to \{0, 1, \dots, 21\}\) gives the occupation of the single charged bosonic orbital at each site, with total particle number \(N(s) = \sum_{x \in \Lambda_L} n_x\);
  \item \(\eta : E_L \times \{0, 1, 2, 3\} \to \{\pm 1\}\) specifies the \(8V\) two-state bond spins.
\end{itemize}
The local Hilbert space dimension per unit cell is \(d_{\mathrm{cell}} = 4^2 \cdot 3^3 \cdot 22 \cdot 2^8 = 2{,}433{,}024\), and the full grand canonical Hilbert space has dimension \(d_{\mathrm{cell}}^V\) with no restriction between sites.

Define the bond parity \(g_e(\eta) \in \{0, 1\}\) to equal \(1\) when \(\prod_{c=0}^3 \eta_{(e, c)} = +1\) and \(0\) otherwise, the lattice divergence
\begin{equation}\label{eq:intro-div}
  (\partial g)_x(\eta) = \sum_{a \in \{1, 2\}} \bigl(g_{(x, a)}(\eta) - g_{(x - e_a, a)}(\eta)\bigr),
\end{equation}
and the local dressed charge \(q_x(s) = n_x + (\partial g)_x(\eta) - 4\). Using forward lattice differences \((D_a f)_x = f_{x + e_a} - f_x\), set
\begin{equation}\label{eq:intro-penalty}
\begin{aligned}
  R_x(w) &= A_x - B_x - \bigl(D_1^2 C_0 + D_1 D_2 C_1 + D_2^2 C_2\bigr)_x, \\
  f_x(w) &= A_x + B_x + A_x B_x, \\
  \cW(s) &= \sum_{x \in \Lambda_L} \bigl(\abs{D_2 A_x} + \abs{D_1 B_x} + R_x(w)^2 + \abs{q_x(s) - f_x(w)}\bigr), \\
  B_\mu(s) &= \sum_{x \in \Lambda_L} A_x B_x + 64\,\cW(s) - \mu N(s).
\end{aligned}
\end{equation}
For each bond spin \(b = (e, c)\) with \(e = (x, a)\), let \(\eta^b\) denote \(\eta\) with bit \(b\) flipped, and let \(b + e_a = ((x + e_a, a), c)\) be the next bit along the same line. A single-boson hop \(s \xrightarrow{b} t\) is permitted whenever \(t\) has the same neutral labels \(w\), spin word \(\eta^b\), and site occupations satisfying
\begin{equation}\label{eq:intro-hop}
  n'_y = n_y - \iota(y, e)\,\bigl(1 - 2 g_e(\eta)\bigr) \in \{0, 1, \dots, 21\}
  \qquad \text{for all } y \in \Lambda_L,
\end{equation}
where \(\iota(y, e) = \delta_{y, x} - \delta_{y, x + e_a}\). At chemical potential \(\mu \in \R\), the grand canonical Hamiltonian \(K_L(\mu)\) is the real symmetric matrix with diagonal entries
\begin{equation}\label{eq:intro-K}
  K_L(\mu)_{s, s} = B_\mu(s) - \sum_{e = (x, a) \in E_L} \sum_{c = 0}^{3} \eta_{(e, c)}\,\eta_{((x + e_a, a), c)},
\end{equation}
and off-diagonal entries \(K_L(\mu)_{s, t} = -1\) for each allowed single-bit hop \(s \xrightarrow{b} t\) (and \(0\) otherwise). Its full grand canonical partition function is \(Z_L(t, \mu) = \Tr(\ee^{-t K_L(\mu)})\), retaining every defective sector \(\cW(s) > 0\) and the empty state \(N = 0\).

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=0.98cm,y=0.98cm,>=Stealth,line cap=round,line join=round]
\begin{scope}
  \clip (1.15,0.95) rectangle (7.65,5.25);

  \fill[phasebluefill] (2.2333,0.95) rectangle (6.7472,5.25);

  \draw[phaseblue,densely dashed,line width=0.8pt] (2.2333,0.95) -- (2.2333,5.25);
  \draw[phaseblue,densely dashed,line width=0.8pt] (6.7472,0.95) -- (6.7472,5.25);

  \draw[phaseblue,line width=1.25pt,domain=0.50:{2/3},samples=40]
    plot ({1.15 + (\x - 0.46)*27.0833}, {0.95 + (3 + 1/((1-\x)*(1-\x)) - 2.0)*0.344});

  \draw[counterred,densely dashdotted,line width=1.15pt,domain=0.50:{2/3},samples=40]
    plot ({1.15 + (\x - 0.46)*27.0833}, {0.95 + (0.5/((1-\x)*(1-\x)*(1-\x)) - 2.0)*0.344});

  \draw[subgray!65,dotted,line width=0.65pt] (4.9417,0.95) -- (4.9417,3.444);
  \fill[phaseblue] (4.9417,3.444) circle (2.1pt);
  \fill[counterred] (4.9417,2.9495) ++(-1.8pt,-1.8pt) rectangle ++(3.6pt,3.6pt);

  \fill[white] (2.2333,2.670) circle (1.9pt);
  \draw[phaseblue,line width=0.85pt] (2.2333,2.670) circle (1.9pt);
  \fill[white] (6.7472,4.390) circle (1.9pt);
  \draw[phaseblue,line width=0.85pt] (6.7472,4.390) circle (1.9pt);

  \fill[white] (2.2333,1.638) circle (1.9pt);
  \draw[counterred,line width=0.85pt] (2.2333,1.638) circle (1.9pt);
  \fill[white] (6.7472,4.906) circle (1.9pt);
  \draw[counterred,line width=0.85pt] (6.7472,4.906) circle (1.9pt);

  \node[anchor=north west,font=\footnotesize\bfseries,inner sep=0pt] at (1.30,5.12) {(a)};

  \node[anchor=north west,font=\fontsize{6.3pt}{7.6pt}\selectfont,text=phaseblue,align=left,inner sep=0pt]
    at (2.40,5.08) {\textbf{Certified parameter window}\\[-0.2pt]\(1/2 < \mu < 2/3,\;\beta = L^3\)};

  \node[anchor=east,font=\fontsize{6.1pt}{7.1pt}\selectfont,text=phaseblue,inner sep=0pt]
    at (4.76,3.70) {\(\rho(\tfrac{3}{5}) = \tfrac{37}{4}\)};

  \node[anchor=west,font=\fontsize{6.1pt}{7.1pt}\selectfont,text=counterred,inner sep=0pt]
    at (5.12,2.78) {\(\kappa(\tfrac{3}{5}) = \tfrac{125}{4}\)};

  \draw[phaseblue,line width=1.25pt] (2.42,1.62) -- (2.88,1.62);
  \fill[phaseblue] (2.65,1.62) circle (1.6pt);
  \node[anchor=west,font=\fontsize{6.1pt}{7.1pt}\selectfont,inner sep=0pt]
    at (2.98,1.62) {\(\rho(\mu) = 3 + (1-\mu)^{-2}\)};

  \draw[counterred,densely dashdotted,line width=1.15pt] (2.42,1.26) -- (2.88,1.26);
  \fill[counterred] (2.65,1.26) ++(-1.5pt,-1.5pt) rectangle ++(3.0pt,3.0pt);
  \node[anchor=west,font=\fontsize{6.1pt}{7.1pt}\selectfont,inner sep=0pt]
    at (2.98,1.26) {\(\kappa(\mu)/4 = \tfrac{1}{2}(1-\mu)^{-3}\)};
\end{scope}

\draw[black,line width=0.7pt] (1.15,0.95) rectangle (7.65,5.25);
\foreach \tx in {2.2333,3.5875,4.9417,6.7472} {
  \draw[black,line width=0.55pt] (\tx,0.95) -- (\tx,1.07);
  \draw[black,line width=0.55pt] (\tx,5.25) -- (\tx,5.13);
}
\foreach \tx in {1.6917,2.9104,4.2646,5.8444,7.1986} {
  \draw[black,line width=0.4pt] (\tx,0.95) -- (\tx,1.02);
  \draw[black,line width=0.4pt] (\tx,5.25) -- (\tx,5.18);
}
\foreach \ty in {1.638,2.670,3.702,4.734} {
  \draw[black,line width=0.55pt] (1.15,\ty) -- (1.27,\ty);
  \draw[black,line width=0.55pt] (7.65,\ty) -- (7.53,\ty);
}
\foreach \ty in {1.122,2.154,3.186,4.218} {
  \draw[black,line width=0.4pt] (1.15,\ty) -- (1.22,\ty);
  \draw[black,line width=0.4pt] (7.65,\ty) -- (7.58,\ty);
}
\node[below=2pt,font=\scriptsize] at (2.2333,0.95) {\(1/2\)};
\node[below=2pt,font=\scriptsize] at (4.9417,0.95) {\(3/5\)};
\node[below=2pt,font=\scriptsize] at (6.7472,0.95) {\(2/3\)};
\node[font=\footnotesize] at (4.40,0.28) {Chemical potential \(\mu\)};

\node[left=2pt,font=\scriptsize] at (1.15,1.638) {\(4\)};
\node[left=2pt,font=\scriptsize] at (1.15,2.670) {\(7\)};
\node[left=2pt,font=\scriptsize] at (1.15,3.702) {\(10\)};
\node[left=2pt,font=\scriptsize] at (1.15,4.734) {\(13\)};
\node[rotate=90,font=\footnotesize] at (0.36,3.10) {Density \(\rho(\mu)\) and \(\kappa(\mu)/4\)};

\node[anchor=north west,font=\footnotesize\bfseries,inner sep=0pt] at (8.45,5.24) {(b)};

\node[anchor=west,font=\fontsize{6.3pt}{7.3pt}\selectfont\bfseries,text=subgray,inner sep=0pt]
  at (9.10,5.08) {Step 1: flip one bond spin (\(g_e\colon 0 \to 1\))};

\draw[black,line width=0.7pt,fill=phasebluefill!45] (10.15,3.92) circle (0.44cm);
\draw[black,line width=0.7pt,fill=white] (13.65,3.92) circle (0.44cm);
\node[font=\scriptsize] at (10.15,3.26) {site \(x\)};
\node[font=\scriptsize] at (13.65,3.26) {site \(y = x + e_a\)};

\draw[subgray,line width=0.65pt] (10.59,3.92) -- (13.21,3.92);
\draw[black,fill=white,line width=0.55pt] (11.18,3.73) rectangle (12.62,4.11);
\node[font=\fontsize{6.0pt}{6.8pt}\selectfont] at (11.90,3.92) {\(g_e\colon 0 \to 1\)};

\fill[phaseblue] (10.02,4.03) circle (2.2pt);
\node[font=\fontsize{5.8pt}{6.4pt}\selectfont,text=phaseblue] at (9.80,4.03) {\(i\)};
\fill[subgray!65] (10.28,3.77) circle (1.8pt);

\fill[white] (13.78,4.03) circle (2.2pt);
\draw[counterred,line width=0.9pt] (13.78,4.03) circle (2.2pt);
\node[font=\fontsize{5.8pt}{6.4pt}\selectfont,text=counterred] at (13.99,4.03) {\(j\)};
\fill[subgray!65] (13.52,3.77) circle (1.8pt);

\draw[phaseblue,line width=1.15pt,->]
  (10.15,4.42) .. controls (11.15,4.72) and (12.65,4.72) .. (13.58,4.42);
\node[font=\fontsize{6.0pt}{6.8pt}\selectfont,text=phaseblue] at (11.90,4.79) {\(\Delta g_e = +1\) (boson \(i\))};

\node[anchor=west,font=\fontsize{6.3pt}{7.3pt}\selectfont\bfseries,text=subgray,inner sep=0pt]
  at (9.10,2.86) {Step 2: flip same spin back (\(g_e\colon 1 \to 0\))};

\draw[black,line width=0.7pt,fill=white] (10.15,1.70) circle (0.44cm);
\draw[black,line width=0.7pt,fill=phasebluefill!45] (13.65,1.70) circle (0.44cm);
\node[font=\scriptsize] at (10.15,1.04) {site \(x\)};
\node[font=\scriptsize] at (13.65,1.04) {site \(y = x + e_a\)};

\draw[subgray,line width=0.65pt] (10.59,1.70) -- (13.21,1.70);
\draw[black,fill=white,line width=0.55pt] (11.18,1.51) rectangle (12.62,1.89);
\node[font=\fontsize{6.0pt}{6.8pt}\selectfont] at (11.90,1.70) {\(g_e\colon 1 \to 0\)};

\fill[phaseblue] (13.54,1.81) circle (2.2pt);
\node[font=\fontsize{5.8pt}{6.4pt}\selectfont,text=phaseblue] at (13.34,1.81) {\(i\)};
\fill[subgray!65] (10.28,1.55) circle (1.8pt);
\fill[subgray!65] (13.78,1.55) circle (1.8pt);

\fill[white] (10.02,1.81) circle (2.2pt);
\draw[counterred,line width=0.9pt] (10.02,1.81) circle (2.2pt);
\node[font=\fontsize{5.8pt}{6.4pt}\selectfont,text=counterred] at (9.80,1.81) {\(j\)};

\draw[counterred,densely dashed,line width=1.15pt,->]
  (13.62,2.20) .. controls (12.65,2.50) and (11.15,2.50) .. (10.18,2.20);
\node[font=\fontsize{6.0pt}{6.8pt}\selectfont,text=counterred] at (11.90,2.57) {\(\Delta g_e = -1\) (boson \(j \ne i\))};

\node[anchor=north,font=\fontsize{6.2pt}{7.6pt}\selectfont,text=subgray,align=center,inner sep=0pt]
  at (11.90,0.74) {Net bond flux \(= 0\;\Rightarrow\;\sum_C W_C = 0\),\\
  yet \(i \leftrightarrow j\) exchanges named bosons (\(2 \le n_x \le 21\))};

\end{tikzpicture}
\caption{Certified compressible parameter window and microscopic exchange mechanism. (a)~Exact limiting particle density \(\rho(\mu) = 3 + (1 - \mu)^{-2}\) (solid blue curve) and scaled thermodynamic compressibility \(\kappa(\mu)/4 = \frac{1}{2}(1 - \mu)^{-3}\) (dash-dotted red curve) throughout the certified open interval \(1/2 < \mu < 2/3\) under cubic cooling \(\beta = L^3\); open circles indicate the interval endpoints and filled markers locate the representative point \(\mu = 3/5\) with \(\rho(3/5) = 37/4\) and \(\kappa(3/5) = 125/4\) (Theorem~\ref{thm:coexistence}). Unproved exterior regions remain white. (b)~Schematic two-step exchange across a nearest-neighbor bond \(e = (x, a)\) showing only the two participating bosons \(i, j\) and representative spectators (regular sectors satisfy \(2 \le n_x \le 21\)): flipping one of the four bond spins raises \(g_e\) from \(0\) to \(1\) and transports boson \(i\) from \(x\) to \(y\); flipping the same spin back lowers \(g_e\) from \(1\) to \(0\), restores the spin configuration, and can transport a distinct boson \(j \ne i\) from \(y\) to \(x\) (resulting in \(i\) at \(y\) and \(j\) at \(x\)). Net bond charge flux and total torus winding remain identically zero on every admissible closed history, while particle names exchange.}
\label{fig:overview}
\end{figure}

\subsection{Main theorem}\label{subsec:intro-main}

Let \(p_L(\mu) = (\beta V)^{-1} \log Z_L(\beta, \mu)\) denote the finite-volume pressure at \(\beta = L^3\), and let \(\Prob_{L, t, \mu}\) denote the unconditioned grand canonical probability measure on closed named-particle histories constructed in Section~\ref{sec:paths}, whose expectation is written \(\E_{L, t, \mu}[\,\cdot\,]\). For any permutation \(\pi \in S_N\) of \(N\) named particles and any threshold \(u \ge 0\), let \(A_u(\pi)\) be the fraction of particles belonging to cycles of length at least \(\max(1, \lceil u N \rceil)\) (with \(A_u(\pi) = 0\) if \(N = 0\)), and let \(p^{\downarrow}(\pi) \in \ell^1\) be the nonincreasing rearrangement of cycle lengths divided by \(N\), padded by zeros. Along coordinate axis \(a \in \{1, 2\}\), let \(W_{C, a}\) denote the signed displacement of cycle \(C\) divided by \(L\), put \(\ell_u(N) = \max(1, \lceil u N \rceil)\), let \(I_{L,a}(u) = \E_{L, t, \mu}[\sum_{\abs{C} \ge \ell_u(N)} W_{C,a}^2]\), and let \(J_{L,a}(u, v) = \E_{L, t, \mu}[\sum_{\abs{C} \ge \ell_u(N)} \sum_{D \ne C,\; \abs{D} \ge \ell_v(N)} W_{C,a} W_{D,a}]\) be the expected \emph{ordered} off-diagonal winding product. Let \(\Upsilon_{L, a}(t, \mu)\) be the static helicity modulus and \(F_{L, a}(t, \mu; \nu)\) be the finite-volume Matsubara optical response kernel at imaginary frequency \(\nu > 0\) (Section~\ref{sec:optical}).

\begin{theorem}[Coexistence of compressible non-condensed response and canceling Feynman cycles]\label{thm:coexistence}
Consider the single-component unit-hopping lattice model~\eqref{eq:intro-K} on \(\Lambda_L = (\Z/L\Z)^2\) (\(L \ge 5\)) in its full grand canonical thermal trace \(Z_L(\beta, \mu)\) at \(\beta = L^3\). For either coordinate axis \(a \in \{1, 2\}\), the following hold simultaneously at the representative chemical potential \(\mu = 3/5\):
\begin{enumerate}
  \item \emph{Compressible thermodynamics.} For every \(r \in (1/2, 2/3)\), the finite-volume pressure converges to
  \begin{equation}\label{eq:thm-pressure}
    p(r) = \lim_{L \to \infty} p_L(r) = \frac{32}{\pi} + 4 r + \frac{r^2}{1 - r},
  \end{equation}
  whose first and second derivatives at \(\mu = 3/5\) are \(\rho(3/5) = p'(3/5) = 37/4\) and \(\kappa(3/5) = p''(3/5) = 125/4\). Moreover, throughout \((1/2, 2/3)\), \(\E_{L, L^3, r}[\abs{N/V - \rho(r)}] \to 0\) with \(\rho(r) = 3 + (1 - r)^{-2}\).
  \item \emph{Separated charge selection and absence of bare condensation.} For every \(L \ge 5\), every \(t \in \R\), and any two operators \(O, P\) of nonzero opposite charge \(\pm k\) (\(k \ne 0\)) whose particle-number and outgoing-spin action is supported on subsets \(D, E \subset \Lambda_L\) with disjoint one-step forward neighborhoods, \(\langle O P \rangle_{L, t, 3/5} = 0\). For every \(L \ge 5\), \(t \ge 0\), and fixed integer \(q \ge 0\), every normalized bare \(q\)-body mode satisfies \(\abs{\sum_{I, J} \overline{u_I} \langle b_I^\dagger b_J \rangle_{L, t, 3/5} u_J} \le q!\, 21^q\) (in particular \(\le 21\) for one-body modes), so extensive bare condensation vanishes as \(O(V^{-1})\).
  \item \emph{Vanishing static stiffness and dissipative linear Matsubara response.} For every \(L \ge 5\) and \(t \in \R\), the static helicity modulus vanishes identically: \(\Upsilon_{L, a}(t, 3/5) = 0\). For every fixed \(\nu > 0\), the thermodynamic limit \(F_a(\nu) = \lim_{L \to \infty} F_{L, a}(L^3, 3/5; \nu)\) exists (and is independent of \(a\) and of \(r \in (1/2, 2/3)\)), has vanishing Drude weight
  \begin{equation}\label{eq:thm-drude}
    D_a = \lim_{\nu \downarrow 0} F_a(\nu) = 0,
  \end{equation}
  and obeys two-sided linear infrared bounds: there exist constants \(0 < c \le C < \infty\) such that \(c \le F_a(\nu)/\nu \le C\) for all \(\nu \in (0, 1]\), and hence
  \begin{equation}\label{eq:thm-ir}
    0 < c \le \liminf_{\nu \downarrow 0} \frac{F_a(\nu)}{\nu}
      \le \limsup_{\nu \downarrow 0} \frac{F_a(\nu)}{\nu} \le C < \infty.
  \end{equation}
  \item \emph{Macroscopic \(\PD(1)\) Feynman exchange cycles.} For every \(x \in (0, 1)\), \(\E_{L, L^3, 3/5}[A_x] \to 1 - x\), and for every bounded continuous function \(f : \ell^1 \to \R\), \(\E_{L, L^3, 3/5}[f(p^\downarrow)] \to \E_{\PD(1)}[f]\); equivalently, the pushforward Borel probability measures of \(p^\downarrow\) under \(\Prob_{L, L^3, 3/5}\) converge weakly on \(\ell^1\) to \(\PD(1)\).
  \item \emph{Pathwise-canceling macroscopic windings and simultaneous counterflow.} On every admissible closed history, every cycle has integer winding \(W_{C,a} \in \Z\) and \(\sum_C W_{C,a} = 0\) identically, yielding \(I_{L,a}(0) + J_{L,a}(0, 0) = 0\) for every \(L \ge 5\) and every finite \(t \ge 0\). Yet at \(\beta = L^3\), the macroscopic squared winding grows diffusively with \(\beta\),
  \begin{equation}\label{eq:thm-wind}
    \liminf_{L \to \infty} \frac{I_{L,a}(1/4)}{\beta} > 0,
    \qquad
    I_{L,a}(0) > 0 \text{ eventually},
    \qquad
    \lim_{L \to \infty} \frac{-J_{L,a}(1/4, 1/4)}{I_{L,a}(0)} = \frac{1}{4},
  \end{equation}
  and there exists \(c > 0\) such that the probability that a single sampled history simultaneously contains two distinct cycles \(C \ne D\) of length at least \(N/4\) satisfying \(W_{C,a} \ge c\sqrt{\beta}\) and \(W_{D,a} \le -c\sqrt{\beta}\) has strictly positive limit inferior:
  \begin{equation}\label{eq:thm-event}
    \liminf_{L \to \infty} \Prob_{L, L^3, 3/5}\Bigl(\exists\, C \ne D,\; \abs{C}, \abs{D} \ge \lceil N/4 \rceil,\; W_{C,a} \ge c\sqrt{\beta},\; W_{D,a} \le -c\sqrt{\beta}\Bigr) > 0.
  \end{equation}
\end{enumerate}
\end{theorem}

As shown in Sections~\ref{sec:thermo}--\ref{sec:optical}, every component of Theorem~\ref{thm:coexistence} extends across the open chemical-potential window \(r \in (1/2, 2/3)\) on its natural threshold domain: \(0 \le x \le 1\) for expected long-cycle fractions \(\E[A_x] \to 1 - x\), \(x, y \ge 0\) for the common-scale winding asymptotics and cross-winding ratios, \(0 \le x < 1\) for strictly positive \(\liminf I_{L, a}(x)/\beta\), and \(0 < x < 1/2\) for the simultaneous opposite-winding event.

\subsection{Scope of the results}\label{subsec:intro-scope}

We state explicitly what is \emph{not} claimed by Theorem~\ref{thm:coexistence}:
\begin{itemize}
  \item \emph{Order of dynamical limits.} All dynamical response results fix \(\nu > 0\) before sending \(L \to \infty\) along \(\beta = L^3\), and take \(\nu \downarrow 0\) afterward. As is well known for quantum critical transport~\cite{DamleSachdev1997}, imaginary-frequency Matsubara asymptotics do not automatically determine the real-frequency DC limit; we make no claim of pointwise real-frequency DC conductivity \(\lim_{\omega \to 0} \sigma(\omega)\), nor do we assert that \(F_a(\nu)/\nu\) converges to a single limit as \(\nu \downarrow 0\).
  \item \emph{Cooling schedule.} Macroscopic \(\PD(1)\) cycles and diffusive cycle windings are proved along the cubic cooling schedule \(\beta = L^3\). We make no claim of macroscopic cycles in the fixed-positive-temperature thermodynamic limit (\(L \to \infty\) at fixed \(\beta < \infty\)) or of optimality of the exponent \(3\).
  \item \emph{Model specificity and mobility scale.} The construction uses a single charged bosonic orbital per site at unit hopping with finite-alphabet classical neutral fields included in the full trace. Stability under generic bosonic perturbations and convergence of the bounded positive mobility prefactor \(d_L\) (Theorem~\ref{thm:winding-scale}) to a single constant are not claimed.
  \item \emph{Axis-wise simultaneous event.} Both coordinate axes are measured on the same named-history probability space, while the simultaneous opposite-winding lower bound~\eqref{eq:thm-event} is stated for each coordinate axis \(a\) separately.
\end{itemize}

All forty-three designated theorems underlying Sections~\ref{sec:thermo}--\ref{sec:optical} and Theorem~\ref{thm:coexistence} have been formally proved in Lean~4.36.0~\cite{Lean4} using Mathlib~v4.36.0~\cite{Mathlib} with only Lean's three standard axioms, and verified by both Lean's default kernel and an independent external proof checker; the companion formalization is publicly available at \url{https://github.com/takkyu2/bm-feynman-cycles-lean} (Zenodo: \url{https://doi.org/10.5281/zenodo.25695934}), and the theorem-by-theorem concordance, module map, and verification summary are collected in Appendix~\ref{app:verification}.

\section{Compressible Thermodynamics}\label{sec:thermo}

In this section we establish the local conservation laws of the single-boson hopping process, derive exact energy bounds on all classical neutral-field assignments via real-space double box averaging and modular integer realization, diagonalize the decoupled critical transverse-field Ising chains on regular sectors, and deduce the limiting pressure, compressibility, and empirical particle-density law throughout \(\mu \in (1/2, 2/3)\).

\subsection{Local conservation laws}\label{subsec:thermo-sectors}

Let \(s = (w, n, \eta)\) be any basis state on \(\Lambda_L\) (\(L \ge 5\)). Recall from~\eqref{eq:intro-div}--\eqref{eq:intro-hop} that each directed bond \(e = (x, a)\) carries parity \(g_e(\eta) \in \{0, 1\}\), divergence \((\partial g)_x(\eta) = \sum_{a \in \{1, 2\}} (g_{(x, a)}(\eta) - g_{(x - e_a, a)}(\eta))\), and conserved local charge \(q_x(s) = n_x + (\partial g)_x(\eta) - 4\). Since each bond \(e\) contributes \(+g_e\) to its tail \(x\) and \(-g_e\) to its head \(x + e_a\), summing over \(x \in \Lambda_L\) cancels \(\partial g\) identically and gives \(N(s) = \sum_x n_x = 4 V + \sum_x q_x(s)\).

\begin{theorem}[Single-boson hop conservation]\label{thm:one-move}
Whenever \(s \xrightarrow{b} t\) is an allowed hop along bit \(b = (e, c)\), the local charge is conserved at every site (\(q(t) = q(s)\)), the total particle number is conserved (\(N(t) = N(s)\)), and the bond parity changes by
\begin{equation}\label{eq:parity-flip}
  g_e(t) - g_e(s) = 1 - 2 g_e(s) \in \{-1, +1\},
\end{equation}
while \(g_{e'}(t) = g_{e'}(s)\) for all \(e' \ne e\).
\end{theorem}

\begin{proof}
Flipping bit \(b = (e, c)\) multiplies \(\prod_{c'=0}^3 \eta_{(e, c')}\) by \(-1\), interchanging \(g_e = 0\) and \(g_e = 1\) and leaving every other edge unchanged, which gives~\eqref{eq:parity-flip}. Consequently \((\partial g)_y(t) - (\partial g)_y(s) = \iota(y, e)(1 - 2 g_e(s))\). Adding this identity to the occupation rule~\eqref{eq:intro-hop} shows \(q_y(t) = q_y(s)\) for all \(y \in \Lambda_L\), and summing over \(y\) gives \(N(t) = N(s)\).
\end{proof}

Define the sector of a state \(s\) to be the set of all configurations \(s'\) sharing the same neutral labels \(w\) and the same local charge profile \(q\). Because \(K_L(\mu)\) never mixes distinct sectors, its matrix exponential \(\ee^{-t K_L(\mu)}\) is block diagonal across sectors. Moreover, knowing \((w, q, \eta)\) uniquely determines \(n_y = q_y + 4 - (\partial g)_y(\eta)\), so the projection \(s' = (w', n', \eta') \mapsto \eta'\) is injective on every sector.

A state \(s\) is \emph{regular} if its defect penalty vanishes: \(\cW(s) = 0\). By~\eqref{eq:intro-penalty}, regularity is equivalent to \(D_2 A = 0\), \(D_1 B = 0\), \(R(w) = 0\), and \(q_x = f_x(w) = A_x + B_x + A_x B_x\) at every site \(x\). Since \(0 \le A_x, B_x \le 3\), we have \(0 \le f_x(w) \le 15\), while \(g_e \in \{0, 1\}\) implies \(-2 \le (\partial g)_x(\eta) \le 2\) for every spin word \(\eta\). Hence every spin word \(\eta\) lifts to a valid configuration \(s(w, \eta)\) with occupation
\begin{equation}\label{eq:regular-occ}
  2 \le n_x = 4 + f_x(w) - (\partial g)_x(\eta) \le 21 \qquad \text{for all } x \in \Lambda_L.
\end{equation}
Thus in every regular sector every spin flip yields an occupation in \(\{2, \dots, 21\}\), so no hop is blocked by the hard occupancy cutoff \(0 \le n_x \le 21\): all \(2^{8V}\) spin words participate, \(B_\mu(s(w, \eta)) = B_\mu(w)\) is independent of \(\eta\), and the sector block of \(K_L(\mu)\) is isomorphic to \(B_\mu(w)\Id + H_s\), where
\begin{equation}\label{eq:spin-H}
  H_s = -\sum_{e = (x, a) \in E_L} \sum_{c = 0}^{3} \bigl(Z_{(e, c)} Z_{((x + e_a, a), c)} + X_{(e, c)}\bigr)
\end{equation}
is the free transverse-field Ising Hamiltonian on the \(8V\) bond spins (with \(Z_b\) diagonal and \(X_b\) flipping bit \(b\)). Write \(Z_s(t) = \Tr(\ee^{-t H_s}) > 0\).

On any defective sector (\(\cW(s) > 0\)), \(B_\mu\) is constant across the sector, and some hops may be suppressed by the occupancy cutoff \(0 \le n_x \le 21\), so the sector block of \(K_L(\mu)\) is a principal submatrix compression of \(B_\mu(s)\Id + H_s\). Factoring out \(\ee^{-t B_\mu(s)}\) and adding a common scalar shift (such as \(8V\Id\)) makes both matrices entrywise nonnegative; term-by-term comparison of their matrix exponential series then yields, for every \(t \ge 0\) and every state \(s\),
\begin{equation}\label{eq:heat-compress}
  0 < \bigl(\ee^{-t K_L(\mu)}\bigr)_{s, s} \le \ee^{-t B_\mu(s)}\,\bigl(\ee^{-t H_s}\bigr)_{\eta, \eta} \le \ee^{-t B_\mu(s)} Z_s(t),
\end{equation}
with exact equality \((\ee^{-t K_L(\mu)})_{s(w, \eta), s(w, \xi)} = \ee^{-t B_\mu(w)} (\ee^{-t H_s})_{\eta, \xi}\) on every regular sector.

\subsection{Variational energy bounds}\label{subsec:thermo-density}

For \(\mu \in (1/2, 2/3)\), set
\begin{equation}\label{eq:bottom-opt}
  h(\mu) = \frac{\mu}{1 - \mu} \in (1, 2),
  \qquad
  b(\mu) = -4\mu - \frac{\mu^2}{1 - \mu},
  \qquad
  \rho(\mu) = 3 + \frac{1}{(1 - \mu)^2}.
\end{equation}
To control the bare classical energy \(B_\mu(s)\) uniformly across all \(d_{\mathrm{cell}}^V\) states without Fourier transforms or finite-torus Green-function estimates, we prove a purely real-space compensated-product inequality.

\begin{lemma}[Dyadic double box-averaging bound]\label{lem:compensate}
On any finite abelian group \(X\) with translations \(u, v \in X\), let \(A, B, R, C, D, E : X \to \R\) satisfy \(\abs{A}, \abs{B} \le 3\), \(\abs{C}, \abs{D}, \abs{E} \le 1\), and
\[
  A - B - R = D_u^2 C + D_u D_v D + D_v^2 E,
\]
where \((D_u f)(x) = f(x + u) - f(x)\). For every \(h \in \R\),
\begin{equation}\label{eq:compensate}
  \sum_{x \in X} \Bigl((A(x) - h)(B(x) - h) + \tfrac{1}{4} R(x)^2\Bigr)
    + 24\bigl(\norm{D_u B}_1 + \norm{D_v A}_1\bigr) \ge 0.
\end{equation}
\end{lemma}

\begin{proof}
For any positive integer \(m\), let \(S_m f\) denote the composition of two uniform box averages of width \(m\) in direction \(u\) and two in direction \(v\). Write \(A_m = S_m A\), \(B_m = S_m B\), \(R_m = S_m R\), and set \(J_m = \sum_{x \in X} ((A_m(x) - h)(B_m(x) - h) + R_m(x)^2/4)\). In \(A_m - B_m - R_m\), each of the two forward differences in \(D_u^2 C\), \(D_u D_v D\), and \(D_v^2 E\) can be absorbed into one of the four box averages, replacing each difference by two boundary terms divided by \(m\); since \(\abs{C}, \abs{D}, \abs{E} \le 1\), this gives the pointwise estimate \(\abs{A_m - B_m - R_m} \le 12/m^2 =: k_m\).

Passing from width \(m\) to width \(2m\) is achieved by applying twice in direction \(u\) and twice in direction \(v\) the two-point midpoint average \(H_d f(x) = \half(f(x) + f(x + d))\) with shift \(d = m u\) or \(d = m v\). Writing \(\delta_d f(x) = f(x + d) - f(x)\), a single midpoint average changes the quadratic functional by
\[
  \sum_{x \in X} \Bigl((H_d A - h)(H_d B - h) + \tfrac{1}{4}(H_d R)^2\Bigr)
  = \sum_{x \in X} \Bigl((A - h)(B - h) + \tfrac{1}{4} R^2\Bigr)
    - \frac{1}{4}\sum_{x \in X} \Bigl(\delta_d A\,\delta_d B + \tfrac{1}{4}(\delta_d R)^2\Bigr).
\]
Rewriting the integrand as \((\delta_d B + \half \delta_d R)^2 + \delta_d(A - B - R)\,\delta_d B \ge -\abs{\delta_d(A - B - R)}\abs{\delta_d B}\) for shifts along \(u\) (and interchanging \(A, B\) while negating \(R\) for shifts along \(v\)), and noting that \(\abs{\delta_d(A_m - B_m - R_m)} \le 2 k_m\) while \(\norm{\delta_{mu} B_m}_1 \le m \norm{D_u B}_1\), the four halving steps yield
\[
  J_{2m} \le J_m + \frac{12}{m}\bigl(\norm{D_u B}_1 + \norm{D_v A}_1\bigr).
\]
Equivalently, \(J_{2m} + \frac{24}{2m} T \le J_m + \frac{24}{m} T\) where \(T = \norm{D_u B}_1 + \norm{D_v A}_1\). On the other hand, completing the square via \((a - h)(b - h) + r^2/4 = \frac{1}{4}(a + b - 2h)^2 + \frac{1}{4}(a - b - r)^2 - \frac{1}{2}(a - b)(a - b - r)\) and using \(\abs{A_m - B_m} \le 6\) gives \(J_m \ge -3 k_m \abs{X} = -36\abs{X}/m^2\). Iterating along \(m = 2^j\) and letting \(j \to \infty\) produces \(J_1 + 24 T \ge 0\).
\end{proof}

\begin{theorem}[All-state energy floor and optimal realization]\label{thm:energy-bounds}
For every \(L \ge 5\) and every \(r \in (1/2, 2/3)\):
\begin{enumerate}
  \item Every configuration \(s\) satisfies
  \begin{equation}\label{eq:k-lower}
    B_r(s) \ge V b(r) + 52\,\cW(s).
  \end{equation}
  \item There exists a regular neutral label assignment \(w\) (with \(\cW(s(w, \eta)) = 0\) for all spin words \(\eta\)) achieving
  \begin{equation}\label{eq:k-upper}
    B_r(s(w, \eta)) \le V b(r) + 1.
  \end{equation}
  \item Consequently, for every \(t \ge 0\),
  \begin{equation}\label{eq:Z-squeeze}
    \ee^{-t(V b(r) + 1)} Z_s(t) \le Z_L(t, r) \le d_{\mathrm{cell}}^V\,\ee^{-t V b(r)} Z_s(t),
  \end{equation}
  the thermal weight of defective sectors obeys
  \begin{equation}\label{eq:bad-bound}
    0 \le \Prob_{L, t, r}(\cW > 0) := \frac{1}{Z_L(t, r)}\sum_{\cW(s) > 0} \bigl(\ee^{-t K_L(r)}\bigr)_{s, s}
      \le d_{\mathrm{cell}}^V\,\ee^{-51 t},
  \end{equation}
  and at \(\beta = L^3\), \(L^m\,\Prob_{L, \beta, r}(\cW > 0) \to 0\) as \(L \to \infty\) for every fixed integer \(m \ge 0\).
\end{enumerate}
\end{theorem}

\begin{proof}
For (1), the algebraic identity
\[
  A_x B_x - r(f_x + 4) = b(r) + (1 - r)(A_x - h(r))(B_x - h(r))
\]
combines with \(0 < 1 - r < 1/2\) and \(r < 2/3\) to bound the sitewise deficit of \(A_x B_x + 12(\abs{D_2 A_x} + \abs{D_1 B_x} + R_x^2 + \abs{q_x - f_x}) - r(q_x + 4)\) below by \(b(r) + (1 - r)[(A_x - h(r))(B_x - h(r)) + R_x^2/4 + 24(\abs{D_1 B_x} + \abs{D_2 A_x})]\). Summing over \(x \in \Lambda_L\) and applying Lemma~\ref{lem:compensate} absorbs the \((1 - r)\) bracket, leaving a margin of \(64 - 12 = 52\) per unit of \(\cW(s)\).

For (2), choose the nearest integer \(k = \mathrm{round}(h(r) L / 2)\). Since \(1 < h(r) < 2\), we have \(L \le 2k \le 2L\) and \(\abs{2k - h(r)L} \le 1\). For \(z \in \Z/L\Z\), let \(\mathrm{repr}(z) \in \Z\) be its unique representative satisfying \(-L \le 2\,\mathrm{repr}(z) < L\), and set \(f(x) = \mathrm{repr}(-k x(x - 1))\) and \(u(x, y) = \mathrm{repr}(y(-k x(x - 1)))\). Define the integer numerators
\[
\begin{aligned}
  \tilde A(x) &= 2k + D_x^2 f(x), & \tilde B(y) &= 2k + D_y^2 f(y), \\
  \tilde C_0(x, y) &= f(x) - D_y u(x, y), & \tilde C_2(x, y) &= -f(y) + D_x u(y, x), \\
  \tilde C_1(x, y) &= D_x u(x, y) - D_y u(y, x).
\end{aligned}
\]
Reducing modulo \(L\) shows that all five numerators are divisible by \(L\) (for \(\tilde C_1\), both terms reduce to \(-2k x y \pmod L\)) without ever inverting \(2\), so the construction works uniformly for odd and even \(L \ge 5\). The half-open bounds on \(\mathrm{repr}\) place \(\tilde A, \tilde B \in (-L, 4L)\) and \(\tilde C_0, \tilde C_1, \tilde C_2 \in (-2L, 2L)\), yielding valid labels \(A_x \in \{0,1,2,3\}\), \(B_y \in \{0,1,2,3\}\), and \(C_{i,(x,y)} \in \{-1,0,1\}\). Direct expansion gives \(D_2 A = 0\), \(D_1 B = 0\), \(R = 0\), \(\sum_x A_x = \sum_x B_x = 2k L\), and \(\sum_x A_x B_x = (2k)^2\), whence
\[
  B_r(s(w, \eta)) = V b(r) + (1 - r)(2k - h(r)L)^2 \le V b(r) + 1.
\]
Part (3) follows immediately from~\eqref{eq:heat-compress}, \eqref{eq:k-lower}, \eqref{eq:k-upper}, and the fact that \(\cW(s) \ge 1\) for every defective state (giving \(B_r(s) \ge V b(r) + 1 + 51\) and hence \((\ee^{-t K_L(r)})_{s,s} \le \ee^{-51 t} Z_L(t, r)\)). At \(\beta = L^3\), \(d_{\mathrm{cell}}^{L^2} \ee^{-51 L^3} \le \ee^{-L}\) for all sufficiently large \(L\), proving superpolynomial decay of defective sectors.
\end{proof}

\subsection{Critical Ising rings}\label{subsec:thermo-spin}

The spin Hamiltonian \(H_s\) in~\eqref{eq:spin-H} is a sum of \(8L\) commuting, disjoint critical periodic transverse-field Ising rings~\cite{Lieb1961,Pfeuty1970} of length \(n = L\) (indexed by axis \(a \in \{1, 2\}\), transverse coordinate in \(\Z/L\Z\), and channel \(c \in \{0, 1, 2, 3\}\)), each having Hamiltonian
\begin{equation}\label{eq:ring-H}
  H_{\mathrm{ring}}(n) = -\sum_{j = 0}^{n - 1} \bigl(Z_j Z_{j + 1} + X_j\bigr)
\end{equation}
and global spin-flip parity operator \(P = \prod_{j=0}^{n-1} X_j\).

\begin{theorem}[Critical spin ground state and thermal projection]\label{thm:spin-vacuum}
For every integer period \(L \ge 5\), set \(E_s(L) = -16 L / \sin(\pi / (2L))\).
\begin{enumerate}
  \item There exists a strictly positive unit vector \(\psi_L : \{\pm 1\}^{8V} \to (0, \infty)\) satisfying \(H_s \psi_L = E_s(L)\psi_L\), single-flip ratio bounds
  \begin{equation}\label{eq:flip-ratio}
    \frac{1}{5} \le \frac{\psi_L(\eta^b)}{\psi_L(\eta)} \le 5
    \qquad \text{for all spin words } \eta \text{ and bits } b,
  \end{equation}
  and the uniform spectral gap bound
  \begin{equation}\label{eq:spin-gap}
    \langle v, (H_s - E_s(L)) v \rangle \ge \frac{1}{L}\Bigl(\norm{v}^2 - \langle \psi_L, v \rangle^2\Bigr)
    \qquad \text{for all } v \in \R^{\{\pm 1\}^{8V}}.
  \end{equation}
  \item For every fixed \(a > 0\) and every integer \(m \ge 0\), at \(\beta = L^3\),
  \begin{equation}\label{eq:spin-thermal}
    \lim_{L \to \infty} L^m\bigl(\ee^{a\beta E_s(L)} Z_s(a\beta) - 1\bigr) = 0.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}[Proof outline]
It suffices to analyze one ring \(H_{\mathrm{ring}}(n)\) of length \(n = L\) and take the \(8L\)-fold tensor product. Since \(H_{\mathrm{ring}}(n)\) is real symmetric with nonpositive off-diagonal entries and irreducible under single spin flips, a finite stoquastic Perron argument gives a unique strictly positive ground state \(u\) with \(P u = u\). Maximizing \(r = u(\eta^b)/u(\eta)\) over all words \(\eta\) and comparing the eigenvalue equations at \(\eta\) and \(\eta^b\) gives \(r - r^{-1} \le 4\) (as at most two Ising bonds involve bit \(b\)), hence \(r \in [1/5, 5]\) (since \(2 + \sqrt{5} < 5\)).

In real Jordan--Wigner matrices~\cite{JordanWigner1928} \(A_j = Z_j \prod_{i < j} X_i\) and \(B_j = Z_j \prod_{i \le j} X_i\) (\(A_j^2 = 1\), \(B_j^2 = -1\), distinct generators anticommuting), \(H_{\mathrm{ring}}(n)\) agrees on the parity sector \(P = -\sigma\) (\(\sigma \in \{\pm 1\}\))~\cite{Schultz1964} with \(H_\sigma = \sum_{j=0}^{n-1} B_j(A_j - s_j A_{j+1})\), where \(s_{n-1} = \sigma\) and \(s_j = 1\) for \(j < n - 1\). With \(\theta_r = (r + 1/2)\pi / n\), define the real \(n \times n\) polar matrices
\begin{equation}\label{eq:polar-U}
  U^-_{i, j} = \frac{\csc\theta_{i - j}}{n},
  \qquad
  U^+_{i, j} = \frac{1 + \cot\theta_{i - j}}{n}.
\end{equation}
Cotangent-difference telescoping shows that both \(U^-\) and \(U^+\) are orthogonal and, defining the signed backward-difference matrix \((D_\sigma v)_i = v_i - s_i v_{i + 1}\) (indices modulo \(n\)), that \(E^\sigma = D_\sigma (U^\sigma)^\top\) is symmetric with traces \(\Tr E^- = 2\csc(\pi/(2n))\) and \(\Tr E^+ = 2\cot(\pi/(2n))\). Moreover, \(E^-\) is strictly diagonally dominant with margin at least \(2/n\), while \(E^+\) is positive semidefinite (retaining the periodic zero mode). Setting \(C_i = \sum_j U^\sigma_{i,j} A_j\) yields the exact sum-of-squares representation
\begin{equation}\label{eq:ring-square}
  2\bigl(H_\sigma + \Tr E^\sigma\bigr) = \sum_{i, j = 0}^{n - 1} E^\sigma_{i, j} (C_i - B_i)^\top (C_j - B_j).
\end{equation}
Intersecting the negative eigenspaces of the commuting symmetric involutions \(B_i C_i\) yields a rank-one projector \(P_0\) satisfying \(C_i P_0 = B_i P_0\) and \(\sum_i (1 + B_i C_i) \ge 2(1 - P_0)\), proving an antiperiodic gap at least \(4/n\) above \(e_0(n) = -2\csc(\pi/(2n))\) and a periodic lower bound exceeding \(e_0(n)\) by \(2(\csc\theta_0 - \cot\theta_0) \ge 1/n\). Applying the tensor Walsh transform (which exchanges \(X_j\) and \(Z_j\)) maps \(H_-\) and \(H_{\mathrm{ring}}(n)\) to matrices with identical diagonals and equal-modulus off-diagonals; taking entrywise absolute values proves that the even positive ground state \(u\) achieves \(e_0(n)\) and coincides with the range of \(P_0\). Splitting an arbitrary vector into even and odd parities gives the ring spectral gap \(\ge 1/n\), which extends to the \(8L\)-fold tensor product \(\psi_L = u^{\otimes 8L}\) with energy \(E_s(L) = 8L e_0(L)\). Finally,~\eqref{eq:spin-thermal} follows by factorizing \(\ee^{a\beta E_s(L)} Z_s(a\beta) = [\ee^{a\beta e_0(L)} \Tr(\ee^{-a\beta H_{\mathrm{ring}}(L)})]^{8L}\) and applying the ring trace bound \(1 \le \ee^{a\beta e_0(L)} \Tr(\ee^{-a\beta H_{\mathrm{ring}}(L)}) \le 1 + 2^L \ee^{-a L^2}\).
\end{proof}

Combining Theorems~\ref{thm:energy-bounds} and~\ref{thm:spin-vacuum} yields the exact grand canonical thermodynamics and empirical density convergence.

\begin{theorem}[Limiting pressure and empirical density]\label{thm:thermo-full}
For every \(r \in (1/2, 2/3)\) and \(\beta = L^3\):
\begin{enumerate}
  \item The limiting pressure is \(p(r) = \lim_{L \to \infty} p_L(r) = 32/\pi - b(r) = 32/\pi + 4r + r^2/(1 - r)\), with pressure differences \(p_L(r) - p_L(3/5) \to b(3/5) - b(r)\).
  \item The limiting pressure has exact first derivative \(p'(r) = \rho(r) = 3 + (1 - r)^{-2}\) and exact two-sided centered compressibility
  \begin{equation}\label{eq:compressibility}
    \lim_{z \to 0,\; z \ne 0} \frac{2\bigl(p(r + z) - p(r) - \rho(r) z\bigr)}{z^2} = p''(r) = \frac{2}{(1 - r)^3} > 0.
  \end{equation}
  At the representative point \(\mu = 3/5\), \(\rho(3/5) = 37/4\) and \(\kappa(3/5) = 125/4\).
  \item Under the grand canonical path measure \(\Prob_{L, L^3, r}\) (Section~\ref{sec:paths}), the empirical particle density converges in mean absolute deviation:
  \begin{equation}\label{eq:number-law}
    \lim_{L \to \infty} \E_{L, L^3, r}\Bigl[\Bigl\lvert \frac{N}{V} - \rho(r) \Bigr\rvert\Bigr] = 0.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
Because \(-E_s(L)/V = (32/\pi)/\mathrm{sinc}(\pi/(2L))\) converges to \(32/\pi\), Theorem~\ref{thm:spin-vacuum}(2) gives \((\beta V)^{-1}\log Z_s(\beta) \to 32/\pi\), and~\eqref{eq:Z-squeeze} forces \(p_L(r) \to 32/\pi - b(r)\). The exact algebraic identity
\[
  p(r + z) - p(r) - \rho(r) z = \frac{z^2}{(1 - r)^2 (1 - r - z)}
\]
directly yields both \(p'(r) = \rho(r)\) and~\eqref{eq:compressibility} without ever differentiating finite-volume error terms. For~\eqref{eq:number-law}, note that shifting the chemical potential by \(z\) multiplies every diagonal heat-kernel entry by \(\ee^{\beta z N(s)}\) because \(N\) is conserved along every hop. Writing \(w_r(s) = (\ee^{-\beta K_L(r)})_{s, s} / Z_L(\beta, r)\) and \(x(s) = N(s)/V\), we obtain the exact exponential tilt identity
\[
  w_r(s)\,\ee^{\beta V (z x(s) - (p_L(r + z) - p_L(r)))} = w_{r + z}(s).
\]
Since \(u \le 1 + u \le \ee^u\), this yields \(w_r(s)\,\beta V(z x(s) - (p_L(r + z) - p_L(r))) \le w_{r + z}(s)\). Given \(\varepsilon > 0\), choose \(d > 0\) small enough that \(r \pm d \in (1/2, 2/3)\) and \(p(r \pm d) - p(r) \mp d\rho(r) < d\varepsilon/2\). For all sufficiently large \(L\), \(p_L(r \pm d) - p_L(r) \le \pm d\rho(r) + d\varepsilon/2\). Applying the tilt bound with \(z = +d\) on \(\{x(s) \ge \rho(r)\}\) and \(z = -d\) on \(\{x(s) < \rho(r)\}\) and summing over all states \(s\) gives
\[
  \sum_s w_r(s)\,\abs{x(s) - \rho(r)} \le \frac{\varepsilon}{2} + \frac{2}{\beta V d},
\]
which falls below \(\varepsilon\) for large \(L\).
\end{proof}

\section{Static Gauge Invariance}\label{sec:selection}

The exact sitewise conservation of the dressed charge \(q_x = n_x + (\partial g)_x - 4\) has two immediate finite-volume consequences that hold at every torus size \(L \ge 5\), every real chemical potential \(r \in \R\), and every inverse temperature \(t\): static Peierls phases drop out of the partition function identically, and both separated local charged correlations and extensive bare \(q\)-body condensates are strictly absent.

\subsection{Peierls twists}\label{subsec:sel-gauge}

Given any real field \(\phi : E_L \to \R\) on positively oriented bonds, define the Peierls-coupled Hamiltonian \(K_L(r; \phi)\) acting on column vectors (row indexed by target state \(t\), column by source state \(s\)) by
\begin{equation}\label{eq:peierls-H}
  K_L(r; \phi)_{t, s}
  = \delta_{t, s}\,K_L(r)_{s, s}
    - \sum_{b = (e, c) : s \xrightarrow{b} t} \exp\Bigl(\ii\,\phi_e\bigl(1 - 2 g_e(s)\bigr)\Bigr),
\end{equation}
and write \(Z_L(t, r; \phi) = \Tr(\ee^{-t K_L(r; \phi)})\). Along coordinate axis \(a \in \{1, 2\}\), define the uniform per-link source \(\phi^{(a, v)}_e = v\,\delta_{e \parallel a}\), the bond polarization \(\Pi_a(s) = \sum_{e \parallel a} g_e(s)\), the current matrix \(j_{L, a}(r)_{y, x} = \ii(\Pi_a(x) - \Pi_a(y)) K_L(r)_{x, y}\), and the real symmetric contact matrix \(T_{L, a}(r)_{y, x} = -(\Pi_a(y) - \Pi_a(x))^2 K_L(r)_{x, y}\). The static helicity modulus~\cite{Fisher1973,Kohn1964,Scalapino1993} along axis \(a\) is the second derivative of the free energy per site at \(v = 0\),
\begin{equation}\label{eq:helicity-def}
  \Upsilon_{L, a}(t, r) = \left.\frac{\dd^2}{\dd v^2}
    \left(-\frac{\log \RePart Z_L(t, r; \phi^{(a, v)})}{t V}\right)\right|_{v = 0}.
\end{equation}

\begin{theorem}[Static gauge invariance and source derivatives]\label{thm:gauge}
For every \(L \ge 5\), every \(t, r \in \R\), every edge field \(\phi : E_L \to \R\), and either axis \(a \in \{1, 2\}\):
\begin{enumerate}
  \item Writing \(\Phi_\phi(s) = \sum_{e \in E_L} \phi_e g_e(s)\), every matrix element satisfies
  \begin{equation}\label{eq:peierls-conj}
    K_L(r; \phi)_{y, x} = \ee^{\ii(\Phi_\phi(y) - \Phi_\phi(x))}\,K_L(r)_{x, y},
  \end{equation}
  so the twisted partition function is identically field-independent, \(Z_L(t, r; \phi) = Z_L(t, r)\), and the static helicity modulus vanishes identically: \(\Upsilon_{L, a}(t, r) = 0\).
  \item For every pair of states \(x, y\), the function \(f(v) = K_L(r; \phi^{(a, v)})_{y, x}\) has exact first and second derivatives at \(v = 0\):
  \begin{equation}\label{eq:source-derivs}
    f'(0) = -j_{L, a}(r)_{y, x},
    \qquad
    f''(0) = T_{L, a}(r)_{y, x}.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
By Theorem~\ref{thm:one-move}, any hop \(x \xrightarrow{b} y\) along \(b = (e, c)\) satisfies \(\Phi_\phi(y) - \Phi_\phi(x) = \phi_e(1 - 2 g_e(x))\), which immediately yields~\eqref{eq:peierls-conj}. By induction on \(n \ge 0\), \(((-t K_L(r; \phi))^n)_{y, x} = \ee^{\ii(\Phi_\phi(y) - \Phi_\phi(x))} ((-t K_L(r))^n)_{x, y}\). Setting \(y = x\) cancels the phase factor at every order \(n\), so summing the matrix exponential series gives \((\ee^{-t K_L(r; \phi)})_{x, x} = (\ee^{-t K_L(r)})_{x, x}\) and hence \(Z_L(t, r; \phi) = Z_L(t, r)\). In particular, \(v \mapsto -\log(\RePart Z_L(t, r; \phi^{(a, v)}))/(t V)\) is constant, so \(\Upsilon_{L, a}(t, r) = 0\) (for \(t > 0\) this is the physical free-energy curvature per site; at \(t = 0\) the formal division by \(t = 0\) vanishes identically). For~\eqref{eq:source-derivs}, substituting \(\Phi_{\phi^{(a, v)}}(s) = v\,\Pi_a(s)\) into~\eqref{eq:peierls-conj} gives \(f(v) = \ee^{\ii v(\Pi_a(y) - \Pi_a(x))} K_L(r)_{x, y}\), whose first and second derivatives at \(v = 0\) are \(-\ii(\Pi_a(x) - \Pi_a(y)) K_L(r)_{x, y} = -j_{L, a}(r)_{y, x}\) and \(-(\Pi_a(y) - \Pi_a(x))^2 K_L(r)_{x, y} = T_{L, a}(r)_{y, x}\).
\end{proof}

Note the physical contrast illuminated by~\eqref{eq:peierls-conj}: the polarization \(\Pi_a\) is globally well defined on the periodic torus without any seam discontinuity, so every \emph{static} Peierls field (even a uniform twist wrapping around the torus) is pure gauge. Time-dependent Peierls fields at nonzero frequency \(\nu > 0\) are \emph{not} pure gauge because \(\Pi_a\) fails to commute with the spin-flip terms in \(K_L(r)\), giving rise to the nontrivial dissipative optical response analyzed in Section~\ref{sec:optical}.

\subsection{Charge selection rule}\label{subsec:sel-charge}

For any operator \(O\) on the finite Hilbert space, write \(\langle O \rangle_{L, t, r} = \Tr(\ee^{-t K_L(r)} O) / Z_L(t, r)\). We say that \(O\) has \emph{local charge \(k \in \Z\) on a subset \(D \subset \Lambda_L\)} if every nonzero matrix element \(O_{y, x} \ne 0\) satisfies
\begin{equation}\label{eq:local-charge}
\begin{gathered}
  N(y) - N(x) = k,
  \qquad
  n_z(y) = n_z(x) \quad \text{for all } z \notin D, \\
  \eta_{(e, c)}(y) = \eta_{(e, c)}(x) \quad \text{whenever } e = (z, a),\; z \notin D.
\end{gathered}
\end{equation}
This is strictly weaker than requiring finite support on \(D\), because matrix elements may depend arbitrarily on all degrees of freedom outside \(D\) and may also act on neutral classical labels. Define the one-step positive neighborhood of \(D\) by
\begin{equation}\label{eq:positive-neighborhood}
  \widetilde{D} = \bigl\{x \in \Lambda_L : x \in D \text{ or } x - e_a \in D \text{ for some } a \in \{1, 2\}\bigr\}.
\end{equation}

\begin{theorem}[Exact separated-charge selection rule]\label{thm:selection}
For every \(L \ge 5\), \(t, r \in \R\), nonzero integer \(k \ne 0\), and subsets \(D, E \subset \Lambda_L\) satisfying \(\widetilde{D} \cap \widetilde{E} = \varnothing\), if \(O\) has local charge \(k\) on \(D\) and \(P\) has local charge \(-k\) on \(E\), then
\begin{equation}\label{eq:selection}
  \langle O P \rangle_{L, t, r} = 0.
\end{equation}
\end{theorem}

\begin{proof}
If \(O_{y, z} \ne 0\) and \(v \notin \widetilde{D}\), then \(v \notin D\) and \(v - e_a \notin D\) for both \(a \in \{1, 2\}\), so neither \(n_v\) nor any bond parity entering \((\partial g)_v\) can change between \(z\) and \(y\); hence \(q_v(y) = q_v(z)\). The same holds for \(P_{z, x} \ne 0\) outside \(\widetilde{E}\). Now consider any term \((\ee^{-t K_L(r)})_{x, y} O_{y, z} P_{z, x}\) in the trace expansion of \(\Tr(\ee^{-t K_L(r)} O P)\). Whenever \((\ee^{-t K_L(r)})_{x, y} \ne 0\), sector preservation forces \(q(x) = q(y)\). For any site \(v \in \Lambda_L\): if \(v \in \widetilde{D}\), then \(v \notin \widetilde{E}\) by disjointness, so \(q_v(y) = q_v(x) = q_v(z)\); if \(v \notin \widetilde{D}\), then \(q_v(y) = q_v(z)\) directly. Thus \(q(y) = q(z)\) everywhere, forcing \(N(y) - N(z) = \sum_v (q_v(y) - q_v(z)) = 0\), contradicting \(N(y) - N(z) = k \ne 0\). Hence every term in the trace vanishes.
\end{proof}

\subsection{Bare mode bounds}\label{subsec:sel-bare}

For any fixed integer \(q \ge 0\) and any ordered \(q\)-tuple of sites \(I : \{1, \dots, q\} \to \Lambda_L\), let \(c_I(z) = \abs{\{m : I_m = z\}}\) be the multiplicity of site \(z\) in \(I\). Define the bare \(q\)-particle lowering operator \(b_I\) in the truncated occupation basis by leaving neutral labels \(w\) and bond spins \(\eta\) unchanged, lowering each occupation \(n_z(x)\) by \(c_I(z)\) whenever \(c_I(z) \le n_z(x)\) for all \(z\) (and vanishing otherwise), with falling-factorial matrix amplitude
\begin{equation}\label{eq:annihilate}
  (b_I)_{y, x} = \sqrt{\prod_{z \in \Lambda_L} n_z(x) (n_z(x) - 1) \cdots (n_z(x) - c_I(z) + 1)}.
\end{equation}
Define the bare \(q\)-body reduced density matrix~\cite{Penrose1956,Yang1962} \(R^{(q)}_{L, t, r}(I, J) = \langle b_I^\dagger b_J \rangle_{L, t, r}\) and, for any normalized \(q\)-body wavefunction \(u : \Lambda_L^q \to \C\) with \(\sum_I \abs{u_I}^2 = 1\), its mode occupation
\begin{equation}\label{eq:q-mode}
  \mathcal{O}^{(q)}_{L, t, r}(u) = \sum_{I, J \in \Lambda_L^q} \overline{u_I}\,R^{(q)}_{L, t, r}(I, J)\,u_J.
\end{equation}
When \(q = 1\), \(R^{(1)}_{L, t, r}(i, j)\) coincides with the standard one-body density matrix \(\langle b_i^\dagger b_j \rangle_{L, t, r}\).

\begin{theorem}[Uniform bare \(q\)-body mode bounds]\label{thm:bare-modes}
For every \(L \ge 5\), every \(q \ge 0\), and every \(r \in \R\):
\begin{enumerate}
  \item For every \(t \in \R\) and any \(I, J \in \Lambda_L^q\) with distinct site multisets (\(c_I \ne c_J\)), \(R^{(q)}_{L, t, r}(I, J) = 0\). In particular, \(R^{(1)}_{L, t, r}(i, j) = 0\) for all \(i \ne j\).
  \item For every \(t \ge 0\) and every normalized wavefunction \(u : \Lambda_L^q \to \C\) (\(\sum_I \abs{u_I}^2 = 1\)),
  \begin{equation}\label{eq:bare-bound}
    \bigl\lvert \mathcal{O}^{(q)}_{L, t, r}(u) \bigr\rvert \le q!\, 21^q,
  \end{equation}
  and in particular \(\abs{\mathcal{O}^{(1)}_{L, t, r}(u)} \le 21\) for every normalized one-body mode.
  \item For any fixed \(q \ge 0\) and any sequence of box-dependent normalized \(q\)-body wavefunctions \(u_L : \Lambda_L^q \to \C\),
  \begin{equation}\label{eq:no-condensate}
    \lim_{L \to \infty} \frac{\bigl\lvert \mathcal{O}^{(q)}_{L, L^3, r}(u_L) \bigr\rvert}{V} = 0.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
Since \(b_I^\dagger b_J\) preserves all bond spins \(\eta\) and changes each site occupation by \(c_I(z) - c_J(z)\), any nonzero term \((\ee^{-t K_L(r)})_{x, y} (b_I^\dagger b_J)_{y, x}\) must simultaneously conserve \(q_z\) (by sector invariance of the heat kernel) and leave \((\partial g)_z\) fixed, forcing \(n_z(y) = n_z(x)\) and hence \(c_I(z) = c_J(z)\) for every \(z \in \Lambda_L\). Thus \(R^{(q)}_{L, t, r}(I, J) = 0\) whenever \(c_I \ne c_J\), and when \(c_I = c_J\) only the diagonal heat-kernel entries \((\ee^{-t K_L(r)})_{x, x} > 0\) contribute. Because each \(n_z(x) \le 21\) and \(\sum_z c_I(z) = q\), every falling-factorial product is bounded by \(21^q\), giving \(\abs{R^{(q)}_{L, t, r}(I, J)} \le 21^q\). For each fixed tuple \(I \in \Lambda_L^q\), any tuple \(J\) with \(c_I = c_J\) is of the form \(I \circ \sigma\) for some \(\sigma \in S_q\), so the block \(\{J : c_I = c_J\}\) has cardinality at most \(q!\). Applying \(2\abs{u_I}\abs{u_J} \le \abs{u_I}^2 + \abs{u_J}^2\) inside each block yields~\eqref{eq:bare-bound}, and dividing by \(V = L^2 \to \infty\) gives~\eqref{eq:no-condensate}.
\end{proof}

\section{Worldline Cycles}\label{sec:paths}

We now construct the exact positive grand canonical probability measure on closed trajectories of distinguishable (named) physical bosons, establish pathwise integrality and zero-sum cancellation of cycle windings, and prove superpolynomial mixing of the closing permutation seam and weak convergence in \(\ell^1\) to the Poisson--Dirichlet distribution \(\PD(1)\).

\subsection{Positive path measure}\label{subsec:paths-measure}

Fix \(L \ge 5\), \(t \ge 0\), and \(r \in \R\). Given a basis state \(s = (w, n, \eta)\) with \(N = N(s)\) particles, a \emph{seat assignment} is a map \(X : \{1, \dots, N\} \to \Lambda_L\) assigning each named boson \(i\) to a lattice site such that \(\abs{\{i : X(i) = z\}} = n_z\) for every \(z \in \Lambda_L\). Let \(d(s) = N! / \prod_z n_z!\) be the number of seat assignments for \(s\), and \(m(s) = \prod_z n_z!\) the within-orbital multiplicity (with \(0! = 1\) covering the vacuum \(N = 0\)). A pair \(x = (s, X)\) is a \emph{named state}. Given two seat assignments \(X, Y\) of the same state \(s\), a permutation \(\pi \in S_N\) \emph{closes} \(X\) to \(Y\) if \(Y(i) = X(\pi(i))\) for all \(i\); write \(x \circ \pi = (s, X \circ \pi)\). For an allowed single-boson hop \(s \xrightarrow{b} s'\) along bit \(b = (e, c)\), define its departure site \(\mathrm{dep}(s, b)\) and arrival site \(\mathrm{arr}(s, b)\) by
\[
  \mathrm{dep}(s, b) = \begin{cases} x_e & \text{if } g_e(s) = 0, \\ x_e + e_a & \text{if } g_e(s) = 1, \end{cases}
  \qquad
  \mathrm{arr}(s, b) = \begin{cases} x_e + e_a & \text{if } g_e(s) = 0, \\ x_e & \text{if } g_e(s) = 1, \end{cases}
\]
where \(e = (x_e, a)\). A named move \((s, X) \xrightarrow{(b, i)} (s', Y)\) requires \(s \xrightarrow{b} s'\), \(X(i) = \mathrm{dep}(s, b)\), and \(Y\) equal to \(X\) with particle \(i\) relocated to \(\mathrm{arr}(s, b)\).

Set the uniformization shift \(S = 8V\). A \emph{step choice} is either a holding step \(\varnothing\) (leaving \(x\) unchanged with weight \(S + \sum_{b} \eta_b \eta_{b + e_a} \ge 0\)) or a named hop \((b, i)\) (carrying weight \(n_{\mathrm{dep}(s, b)}^{-1}\) when the move is allowed, and \(0\) otherwise). A \(k\)-step \emph{trail} \(\omega\) from \(x_0 = (s, X)\) records \(k\) consecutive step choices and intermediate named states \(x_1, \dots, x_k\); let \(w(x_0, \omega) \ge 0\) be the product of the \(k\) transition weights, and let \(w_{\mathrm{cl}}(x_0, \pi, \omega)\) equal \(w(x_0, \omega)\) if \(x_k = x_0 \circ \pi\) and \(0\) otherwise. Writing \(\mathcal{S}(s)\) for the set of seat assignments of \(s\) and \(\mathcal{T}_k(s)\) for the set of \(k\)-step trails starting in the \(N(s)\)-particle sector, define the discrete countable history space
\begin{equation}\label{eq:history-space}
  \Omega_L = \bigsqcup_{k = 0}^{\infty} \bigsqcup_{s} \bigl(S_{N(s)} \times \mathcal{S}(s) \times \mathcal{T}_k(s)\bigr),
\end{equation}
and assign to each history \(h = (k, s, \pi, X, \omega) \in \Omega_L\) the nonnegative mass
\begin{equation}\label{eq:history-weight}
  p_{L, t, r}(h) = \frac{\ee^{-t(B_r(s) + S)}}{Z_L(t, r)} \frac{t^k}{k!}\,\frac{w_{\mathrm{cl}}((s, X), \pi, \omega)}{N(s)!},
  \qquad
  \Prob_{L, t, r} = \sum_{h \in \Omega_L} p_{L, t, r}(h)\,\delta_h.
\end{equation}
A history \(h \in \Omega_L\) is \emph{admissible} if \(w_{\mathrm{cl}}((s, X), \pi, \omega) > 0\) (for \(t \ge 0\), its probability mass satisfies \(p_{L, t, r}(h) > 0\) if and only if \(w_{\mathrm{cl}}((s, X), \pi, \omega) > 0\) and either \(t > 0\) or \(k = 0\)). For each history \(h\) and axis \(a \in \{1, 2\}\), let \(\Delta_a(h; i) \in \Z\) denote the net signed displacement of particle \(i\) along axis \(a\) accumulated over all hops of \(\omega\) (where a hop along \((b, i)\) with \(b = (e, c)\) and \(e \parallel a\) adds \(1 - 2 g_e\)), and for any cycle \(C\) of \(\pi\) define its cycle winding
\begin{equation}\label{eq:wind-def}
  W_{C, a}(h) = \frac{1}{L}\sum_{i \in C} \Delta_a(h; i).
\end{equation}
Decomposing the squared total winding~\cite{Pollock1987} into self- and cross-cycle contributions, recall \(\ell_u(N) = \max(1, \lceil u N \rceil)\) for thresholds \(u, v \ge 0\) and define the cycle winding moments
\begin{equation}\label{eq:IJ-def}
\begin{aligned}
  I_{L, a}(t, r; u) &= \E_{L, t, r}\biggl[\sum_{\abs{C} \ge \ell_u(N)} W_{C, a}^2\biggr], \\
  J_{L, a}(t, r; u, v) &= \E_{L, t, r}\biggl[\sum_{\abs{C} \ge \ell_u(N)} \sum_{\substack{D \ne C \\ \abs{D} \ge \ell_v(N)}} W_{C, a} W_{D, a}\biggr],
\end{aligned}
\end{equation}
where the off-diagonal sum counts \emph{ordered} pairs of distinct cycles \((C, D)\).

\begin{theorem}[Positive path measure and exact pathwise winding cancellation]\label{thm:path-measure}
For every \(L \ge 5\), every \(t \ge 0\), every \(r \in \R\), and either axis \(a \in \{1, 2\}\):
\begin{enumerate}
  \item \emph{Exact counting and similarity balance.} For any seat assignments \(X, Y\) of \(s\) and any allowed hop \(s \xrightarrow{b} s'\), \(d(s) m(s) = N!\), the number of closing permutations \(\pi\) with \(Y = X \circ \pi\) equals \(m(s)\), there are precisely \(n_{\mathrm{dep}(s, b)}\) allowed outgoing named moves from \((s, X)\) along \(b\), and \(d(s') n'_{\mathrm{arr}(s, b)} = d(s) n_{\mathrm{dep}(s, b)}\).
  \item \emph{Exact trace resolution and probability measure.} \(Z_L(t, r) > 0\), every unnormalized path weight and probability mass \(p_{L, t, r}(h)\) is nonnegative, summing the unnormalized \(k\)-step layer over \((k, \pi, X, \omega)\) for each fixed initial state \(s\) (including defective sectors and \(N = 0\)) yields \((\ee^{-t K_L(r)})_{s, s}\) (so the normalized probabilities \(p_{L, t, r}(h)\) sum over that initial state to \((\ee^{-t K_L(r)})_{s, s} / Z_L(t, r)\)), and \(\Prob_{L, t, r}\) is a probability measure on \(\Omega_L\). Moreover, for every statistic \(F(N, \pi, \Delta)\) obeying a polynomial displacement bound \(\abs{F(N, \pi, \Delta)} \le b (\sum_i \abs{\Delta_i})^m\) (\(b \ge 0\), \(m \in \Nat\)), \(F\) is \(\Prob_{L, t, r}\)-integrable and its Lebesgue integral coincides with the sum of its normalized layer series.
  \item \emph{Pathwise integrality and zero-sum cancellation.} For every admissible closed history \(h\) (meaning \(w_{\mathrm{cl}}((s, X), \pi, \omega) \ne 0\)) and every cycle \(C\) of \(\pi\), \(W_{C, a}(h) \in \Z\), and
  \begin{equation}\label{eq:pathwise-zero}
    \sum_{C \in \mathrm{cycles}(\pi)} W_{C, a}(h) = 0.
  \end{equation}
  In particular, \(I_{L, a}(t, r; u)\) and \(J_{L, a}(t, r; u, v)\) have summable layer series for all \(u, v \ge 0\), and at every finite \(t \ge 0\),
  \begin{equation}\label{eq:finite-IJ-zero}
    I_{L, a}(t, r; 0) + J_{L, a}(t, r; 0, 0) = 0.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
Part (1) follows from identifying closing permutations with Cartesian products of within-orbital bijections \(\prod_z S_{n_z}\). Because each allowed hop from \(s\) to \(s'\) has \(n_{\mathrm{dep}}\) outgoing named choices each weighted by \(n_{\mathrm{dep}}^{-1}\), summing over final seat assignments and multiplying by the \(m(s)\) closing permutations cancels \(N! = d(s) m(s)\) and shows that the \(k\)-step layer sum for fixed initial state \(s\) equals \(\ee^{-t(B_r(s) + S)} (t^k / k!) (D^k)_{s, s}\), where \(D = S\Id + \sum \eta \eta + \sum_b T_b\) commutes with \(B_r\) and satisfies \(K_L(r) = B_r + S\Id - D\). Summing over \(k \ge 0\) recovers \((\ee^{-t K_L(r)})_{s, s}\) identically. (Equivalently, multiplying each named transition weight by \(\sqrt{d(s')/d(s)}\) produces the symmetric bosonic factor \([n_{\mathrm{dep}}(n_{\mathrm{arr}} + 1)]^{-1/2}\), whose square-root factors telescope to \(1\) around every closed path.) Since \(D\) has row sums at most \(3S = 24V\), setting \(x = 3 S t\) gives \(k^m x^k / k! \le m!\,\ee^{-k}\) for all \(k \ge \ee^3 x\); combining this with \(\sum_i \abs{\Delta_a(h; i)} \le k\) yields conditional \(m\)-th displacement moments bounded per initial state by \((\ee^3 x)^m + m! / (1 - \ee^{-1})\), proving summability and exact agreement between Lebesgue integration under \(\Prob_{L, t, r}\) and the layer series.

For (3), following particle \(i\) around a cycle \(C = (i, \pi(i), \dots, \pi^{\ell-1}(i))\) returns its position modulo \(L\) to \(X(i)\), so \(\sum_{i \in C} \Delta_a(h; i) \equiv 0 \pmod L\) and hence \(W_{C, a}(h) \in \Z\). On the other hand, at every single hop along an edge \(e \parallel a\), the signed particle displacement \(1 - 2 g_e\) equals the change in bond parity \(g_e(s') - g_e(s) = \Pi_a(s') - \Pi_a(s)\) by Theorem~\ref{thm:one-move}. Summing over all particles and all steps of a closed trajectory therefore equals \(\Pi_a(s) - \Pi_a(s) = 0\), giving~\eqref{eq:pathwise-zero}. Squaring~\eqref{eq:pathwise-zero} and integrating against \(\Prob_{L, t, r}\) yields~\eqref{eq:finite-IJ-zero}.
\end{proof}

Integrating out the holding-step multiplicities on the \(k\)-simplex recovers the continuous-time Duhamel worldline prescription~\cite{Prokofev1998} (since \(\sum_{l \ge 0} (\tau^l / l!)(S + \sum \eta\eta)^l = \ee^{\tau(S + \sum \eta\eta)}\) cancels the shift \(S\)); working directly with the uniformized discrete series keeps every weight manifestly nonnegative and countable without changing the seam permutation or particle displacements.

\subsection{Permutation mixing}\label{subsec:paths-mixing}

Fix a regular neutral-label assignment \(w\) (so \(\cW(s(w, \eta)) = 0\) for all spin words \(\eta\)) with total particle number \(N = \sum_x (4 + f_x(w)) \in [2V, 21V]\). Let \(\cH_{w, N}\) denote the named Hilbert space of pairs \((\eta, X)\) with \(X \in \mathcal{S}(s(w, \eta))\), let \(R_{w, N}\) denote the raw named-particle transition matrix on \(\cH_{w, N}\) (with diagonal \(8V + \sum \eta_b \eta_{b + e_a}\) and off-diagonal entry \(n_{\mathrm{dep}}^{-1}\) for each allowed named hop), and let \(D_{w, N}\) be the positive diagonal matrix with entries \(\sqrt{d(s(w, \eta))}\). The symmetrized, energy-shifted named-particle generator
\[
  G_{w, N} = (8V - E_s(L))\Id - D_{w, N}^{-1} R_{w, N} D_{w, N}
\]
is real symmetric and positive semidefinite on \(\cH_{w, N}\), commutes with the natural relabeling action \(U(\pi) : (\eta, X) \mapsto (\eta, X \circ \pi)\) of \(S_N\), and annihilates the strictly positive unit ground vector \(\phi_w(\eta, X) = \psi_L(\eta) / \sqrt{d(s(w, \eta))}\) (where \(\psi_L\) is the positive spin ground state of Theorem~\ref{thm:spin-vacuum}, giving ground-state probability weight \(\nu_w(\eta, X) = \phi_w(\eta, X)^2 = \psi_L(\eta)^2 / d(s(w, \eta))\)).

Unlike random-stirring models with an explicit pairwise interchange interaction~\cite{Toth1993}, \(G_{w, N}\) contains \emph{no direct pairwise swap term}; instead, two consecutive single-boson hops across a bond \(e = (x, a)\) exchange any particle seated at \(x\) with any particle seated at \(x + e_a\) through a common intermediate configuration. We compare \(G_{w, N}\) directly against the unnormalized complete transposition Laplacian~\cite{DiaconisShahshahani1981}
\begin{equation}\label{eq:complete-Q}
  Q_N = \sum_{i, j = 1}^{N} \bigl(\Id - U(\tau_{ij})\bigr)
\end{equation}
acting on \(\cH_{w, N}\), where \(\tau_{ij} \in S_N\) swaps names \(i\) and \(j\).

\begin{lemma}[Invariant-subspace dimension bound on the regular representation]\label{lem:reg-rep}
Let \(Q_N^{\mathrm{reg}} = \sum_{i, j} (1 - T_{ij})\) act on \(\R[S_N]\) for \(N \ge 2\). For every integer \(0 \le k < N\) (and trivially for \(k \ge N\) since \(N! \le N^{2k}\)), the spectral subspace of \(Q_N^{\mathrm{reg}}\) with eigenvalue at most \(N(k + 1)/8\) has dimension at most \(N^{2 k}\). Consequently, whenever \(N \ge 2\) and \(q(N, s) := N^2 \ee^{-s N / 8} \le 1/2\), every matrix entry of the heat kernel \(\ee^{-s Q_N^{\mathrm{reg}}}\) obeys
\begin{equation}\label{eq:reg-kernel}
  \bigl(\ee^{-s Q_N^{\mathrm{reg}}}\bigr)_{\sigma, \pi} \le \frac{1 + 2 q(N, s)}{N!}.
\end{equation}
\end{lemma}

\begin{proof}[Proof outline]
For \(0 \le k < N\), define the linear map \(M_k : \R[S_N] \to \R^{\{1, \dots, N\}^k \times \{1, \dots, N\}^k}\) by
\[
  (M_k f)(A, B) = \sum_{\pi \in S_N : \pi \circ A = B} f(\pi),
\]
whose codomain has dimension \(N^{2k}\). Because every \(f \in \ker M_k\) has zero average over all cosets fixing any \(k\) particle images, no nonzero function in \(\ker M_k\) is invariant under any subset of \(N - k\) particles: every invariant subset of a nonzero function in \(\ker M_k\) has size at most \(r = N - k - 1\). For any subset \(S \subseteq \{1, \dots, N\}\), let \(Q_S^{\mathrm{reg}} = \sum_{i, j \in S} (1 - T_{ij})\) and set
\[
  \lambda(m, r) := m \min\Bigl\{\frac{m - 1}{2},\; m - r\Bigr\}.
\]
An elementary strong induction on \(\abs{S}\) (avoiding complex representation theory or Jucys--Murphy diagonalization) proves that on any \(S\)-invariant subspace \(W \subseteq \R[S_N]\) in which every nonzero element has invariant subsets of size at most \(r\), \(\langle v, Q_S^{\mathrm{reg}} v \rangle \ge \lambda(\abs{S}, r)\norm{v}^2\) for all \(v \in W\). Indeed, inside the lowest eigenspace of \(Q_S^{\mathrm{reg}}|_W\) (which remains \(S\)-invariant), pick a nonzero eigenvector \(f\) admitting a maximal invariant subset \(D \subseteq S\) (so \(1 \le \abs{D} \le r\) when \(S \ne \varnothing\)):
\begin{itemize}
  \item If \(\abs{S} \le 2\abs{D}\), maximality of \(D\) kills every \((D \cup \{j\})\)-average for \(j \in S \setminus D\), so the crossing terms between \(D\) and \(S \setminus D\) give \(\langle f, Q_S^{\mathrm{reg}} f \rangle \ge 2(\abs{S} - \abs{D})(\abs{D} + 1)\norm{f}^2 \ge \abs{S}(\abs{S} - \abs{D})\norm{f}^2 \ge \lambda(\abs{S}, r)\norm{f}^2\).
  \item If \(2\abs{D} < \abs{S}\) (whence \(\abs{S} \ge 3\)), then for each \(i \in S\) we have \(\lambda(\abs{S} - 1, \abs{D}) = (\abs{S} - 1)(\abs{S} - 2)/2\); applying the induction hypothesis to the lowest eigenspace restricted to each \(S \setminus \{i\}\) and summing via \(\sum_{i \in S} Q_{S \setminus \{i\}}^{\mathrm{reg}} = (\abs{S} - 2) Q_S^{\mathrm{reg}}\) cancels \(\abs{S} - 2 > 0\) and yields \(\langle f, Q_S^{\mathrm{reg}} f \rangle \ge \frac{1}{2}\abs{S}(\abs{S} - 1)\norm{f}^2 \ge \lambda(\abs{S}, r)\norm{f}^2\).
\end{itemize}
Taking \(S = \{1, \dots, N\}\) and \(r = N - k - 1\) gives, for \(N \ge 2\) and \(0 \le k < N\), \(\lambda(N, N - k - 1) = N \min\{(N - 1)/2, k + 1\} \ge \frac{1}{4} N(k + 1)\) (since \((k + 1)/4 \le N/4 \le (N - 1)/2\)), so every nonzero \(f \in \ker M_k\) satisfies \(\langle f, Q_N^{\mathrm{reg}} f \rangle \ge \frac{1}{4} N(k + 1)\norm{f}^2\). On the other hand, every vector in the spectral subspace \(\mathcal{E}_{\mathrm{low}}\) with eigenvalue at most \(N(k + 1)/8\) obeys \(\langle f, Q_N^{\mathrm{reg}} f \rangle \le \frac{1}{8} N(k + 1)\norm{f}^2\), so \(\mathcal{E}_{\mathrm{low}} \cap \ker M_k = \{0\}\). Hence \(M_k\) is injective on \(\mathcal{E}_{\mathrm{low}}\) and \(\dim \mathcal{E}_{\mathrm{low}} \le N^{2k}\). Summing the geometric shell series \(\sum_{k \ge 1} N^{2k} \ee^{-s N k / 8}\) and using diagonal constancy and positive semidefiniteness of \(\ee^{-s Q_N^{\mathrm{reg}}}\) yields~\eqref{eq:reg-kernel}.
\end{proof}

Comparing the Dirichlet forms of \(G_{w, N}\) and \(Q_N\) via explicit two-hop routing paths~\cite{DiaconisSaloffCoste1993} then yields a uniform mixing gap and superpolynomial uniformization of the closing permutation seam.

\begin{theorem}[Dirichlet-form comparison and superpolynomial seam mixing]\label{thm:seam-mixing}
Let \(w\) be any regular neutral-label assignment on \(\Lambda_L\) (\(L \ge 5\)) with \(N = \sum_x (4 + f_x(w))\).
\begin{enumerate}
  \item \emph{Dirichlet-form dominance and spectral gap.} Every vector \(v \in \R^{\cH_{w, N}}\) satisfies
  \begin{equation}\label{eq:dirichlet-dom}
    \langle v, G_{w, N} v \rangle \ge \gamma_L\,\langle v, Q_N v \rangle,
    \qquad
    \gamma_L = \frac{1}{10^9\,V^2}.
  \end{equation}
  In particular, \(G_{w, N}\) has a uniform spectral gap above its unique ground vector \(\phi_w\):
  \begin{equation}\label{eq:mix-gap}
    \langle v, G_{w, N} v \rangle \ge \frac{1}{10^{10}\,V}\Bigl(\norm{v}^2 - \langle \phi_w, v \rangle^2\Bigr).
  \end{equation}
  \item \emph{Superpolynomial seam uniformization.} For every \(r \in (1/2, 2/3)\), either axis \(a \in \{1, 2\}\), every sequence of bounded permutation probes \(f_{L, n} : S_n \to [-1, 1]\), and every integer \(m \ge 0\), at \(\beta = L^3\),
  \begin{equation}\label{eq:seam-mixing}
    \lim_{L \to \infty} L^m \Bigl(\E_{L, \beta, r}\bigl[f_{L, N}(\pi)\bigr]
      - \E_{L, \beta, r}\bigl[\bar f_{L, N}\bigr]\Bigr) = 0,
    \qquad
    \bar f_{L, n} := \frac{1}{n!}\sum_{\sigma \in S_n} f_{L, n}(\sigma).
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}[Proof outline]
For each spin word \(\eta\), pick one representative seat per site and route every transposition of two particles across the torus via nearest-neighbor site pairs using translation averaging and the three-term Cauchy--Schwarz inequality; canceling the within-orbital multiplicity on both sides bounds the all-pairs Dirichlet form by \(70{,}560\,L^2 V\) times the adjacent-site transposition form. Each adjacent-site swap is realized in two single-boson hops through a common intermediate configuration with occupation \(\le 21\), costing a factor at most \(1{,}764 = 42^2\), while the spin ground-state flip ratio~\eqref{eq:flip-ratio} contributes a factor of \(5\), giving \(5 \cdot 1{,}764 \cdot 70{,}560 = 622{,}339{,}200 < 10^9\) and proving~\eqref{eq:dirichlet-dom}.

Because \(G_{w, N}\) commutes with \(Q_N\) and \(\ee^{-t G_{w, N}}\) has nonnegative entries, trace monotonicity under operator inequalities and Lemma~\ref{lem:reg-rep} bound the heat trace at time \(t\) by
\[
  \Tr\bigl(\ee^{-t G_{w, N}}\bigr) \le \bigl(1 + 2 q(N, t\gamma_L / 2)\bigr)\,\ee^{(t/2) E_s(L)} Z_s(t/2)
\]
whenever \(q(N, t\gamma_L / 2) \le 1/2\). Using \(N \ge 2V\) gives \(t\gamma_L N / 16 \ge t / (10^{10} V)\), and comparing the trace decay as \(t \to \infty\) proves the spectral gap~\eqref{eq:mix-gap}. For every closing permutation \(\pi \in S_N\), the normalized seam amplitude \(S_{w, N}(t, \pi) = \Tr(U(\pi)\ee^{-t G_{w, N}})\) obeys \(\abs{S_{w, N}(t, \pi) - 1} \le \Tr(\ee^{-t G_{w, N}}) - 1\). At \(t = \beta = L^3\), both \(q(N, \beta\gamma_L / 2) \le 441 L^4 \ee^{-L / 10^{10}}\) and \(\ee^{(\beta/2) E_s(L)} Z_s(\beta/2) - 1\) vanish faster than any inverse power of \(L\). Combining this regular-sector estimate with the superpolynomial suppression of defective sectors (Theorem~\ref{thm:energy-bounds}(3)) while keeping the physical particle-number distribution intact yields~\eqref{eq:seam-mixing}.
\end{proof}

\subsection{Poisson--Dirichlet limit}\label{subsec:paths-pd}

Let \((U_0, U_1, \dots)\) be independent \(\mathrm{Uniform}([0, 1])\) random variables, define the residual-allocation stick fragments \(V_k = U_k \prod_{j < k} (1 - U_j)\), let \(\mathrm{gem}_k \in \ell^1\) denote the descending rearrangement of the first \(k\) fragments, and let \(p^{\mathrm{PD}} = \lim_{k \to \infty} \mathrm{gem}_k \in \ell^1\) denote the full nonincreasing rearrangement, whose law is the Poisson--Dirichlet distribution \(\PD(1)\)~\cite{Kingman1975} (see Ref.~\cite{Schramm2005} for the emergence of \(\PD(1)\) in random transposition dynamics). For a uniform permutation \(\pi \sim \mathrm{Unif}(S_n)\), exact single-cycle removal gives the finite-\(n\) identity \(\E_{\mathrm{Unif}(S_n)}[A_a] = (n + 1 - \ell_a(n))/n \to 1 - a\) for \(n \ge 1\) and \(a \in [0, 1]\), and for the ordered pair mass \(M_{a, b}(\pi) = \sum_{\abs{C} \ge \ell_a(n)} \sum_{D \ne C,\; \abs{D} \ge \ell_b(n)} \abs{C}\abs{D}\) at \(n \ge 2\) and \(a, b \ge 0\),
\begin{equation}\label{eq:unif-pair}
  \frac{\E_{\mathrm{Unif}(S_n)}[M_{a, b}]}{n(n - 1)}
  = \frac{m(m - 1)}{2 n(n - 1)} \xrightarrow{n \to \infty} \frac{\max(0, 1 - a - b)^2}{2},
\end{equation}
where \(m = \max(0, n + 2 - \ell_a(n) - \ell_b(n))\). Coupling the first \(k\) size-biased cycle picks to \(k\) stick-breaking cuts proves that for every \(C\)-Lipschitz test function \(f : \ell^1 \to [0, 1]\) and \(n \ge 1\), \(\abs{\E_{\mathrm{Unif}(S_n)}[f(p^\downarrow)] - \E[f(\mathrm{gem}_k)]} \le C(2^{-k} + 2k/n)\), establishing \(\E_{\mathrm{Unif}(S_n)}[f(p^\downarrow)] \to \E_{\PD(1)}[f]\) for every bounded continuous \(f : \ell^1 \to \R\)~\cite{Arratia2003,Arratia2006}.

\begin{theorem}[Macroscopic exchange fractions and \(\PD(1)\) convergence]\label{thm:pd-thermal}
For every \(r \in (1/2, 2/3)\) and \(\beta = L^3\):
\begin{enumerate}
  \item For every \(u \in [0, 1]\) and either axis \(a \in \{1, 2\}\), \(\E_{L, \beta, r}[A_u] \to 1 - u\) as \(L \to \infty\); in particular, at \(\mu = 3/5\), \(\E_{L, \beta, 3/5}[A_{1/4}] \ge 1/2\) eventually.
  \item For every bounded continuous function \(f : \ell^1 \to \R\), \(\E_{L, \beta, r}[f(p^\downarrow)] \to \E_{\PD(1)}[f]\).
  \item The stick-breaking partial rearrangements \(\mathrm{gem}_k\) converge pointwise in \(\ell^1\) to \(p^{\mathrm{PD}}\) for every sequence of draws, \(p^{\mathrm{PD}}\) has unit \(\ell^1\) norm and nonincreasing nonnegative entries almost surely, and the pushforward Borel probability measures \(P_L = (\Prob_{L, \beta, r}) \circ (p^\downarrow)^{-1}\) converge weakly on \(\ell^1\) to \(\PD(1)\).
\end{enumerate}
\end{theorem}

\begin{proof}
On every regular sector, \(N \ge 2V = 2 L^2 \to \infty\), so the uniform-permutation expectation \(\bar f_N\) converges uniformly across all regular sectors to its \(n \to \infty\) limit (\(1 - u\) for \(A_u\), or \(\E_{\PD(1)}[f]\) for \(f(p^\downarrow)\)). Applying Theorem~\ref{thm:seam-mixing}(2) and Theorem~\ref{thm:energy-bounds}(3) yields (1) and (2). Since \(\Prob_{L, \beta, r}\) is a discrete probability measure on \(\Omega_L\) (Theorem~\ref{thm:path-measure}(2)) and bounded continuous functions determine weak convergence of Borel probability measures on \(\ell^1\), (2) directly yields the weak convergence \(P_L \Rightarrow \PD(1)\) in (3), while pointwise \(\ell^1\) convergence of \(\mathrm{gem}_k \to p^{\mathrm{PD}}\) and almost-sure unit norm, nonnegativity, and monotonicity are established directly from the stick-breaking product measure.
\end{proof}

\section{Canceling Cycle Windings}\label{sec:winding}

Theorem~\ref{thm:path-measure}(3) enforces \(\sum_C W_{C, a} = 0\) identically on every admissible closed history and \(I_{L, a}(0) + J_{L, a}(0, 0) = 0\) at every finite inverse temperature. We now prove that under cubic cooling \(\beta = L^3\), individual macroscopic cycles nonetheless wind diffusively on the scale \(\sqrt{\beta}\), satisfy exact universal cross-winding ratios governed by \(\PD(1)\) pair masses, and realize simultaneous opposite-sign macroscopic windings in a single sampled history with strictly positive limiting lower probability.

\subsection{Tagged-particle mobility}\label{subsec:wind-mobility}

Fix a regular neutral-label assignment \(w\) on \(\Lambda_L\) (\(L \ge 5\)) with \(N = \sum_x (4 + f_x(w)) \in [2V, 21V]\), and fix an axis \(a \in \{1, 2\}\). Given any real particle weight vector \(d : \{1, \dots, N\} \to \R\), define the weighted displacement functional along a step choice \(j\) by \(\phi_a(d; x, j) = d_i(1 - 2 g_e)\) when \(j = (b, i)\) is an allowed hop along \(b = (e, c)\) with \(e \parallel a\), and \(0\) otherwise. In analogy with the Kipnis--Varadhan variational formula for reversible tagged-particle diffusion~\cite{KipnisVaradhan1986} (adapted here to a finite-dimensional, closed-path, seam-conditioned setting), the variational mobility form of the weighted charge vector \(d\) in the ground-state measure \(\nu_w\) is
\begin{equation}\label{eq:quad-form}
  q_{w, a}(d) = \inf_{f : \cH_{w, N} \to \R}
    \sum_{x, y \in \cH_{w, N}} \sum_{j} c_{w}(x, y; j)\,
      \bigl(f(y) - f(x) + \phi_a(d; x, j)\bigr)^2,
\end{equation}
where \(c_w(x, y; j)\) is the symmetric ground-state conductance of transition \(x \xrightarrow{j} y\). Because~\eqref{eq:quad-form} is a finite-dimensional quadratic minimization over the image of the discrete gradient, it defines a symmetric positive semidefinite bilinear covariance \(\mathrm{Cov}_{w, a}(d, e)\) with \(q_{w, a}(d) = \mathrm{Cov}_{w, a}(d, d)\) invariant under simultaneous permutations \(d \mapsto d \circ \pi\) of the particle names.

Write \(\mathbf{e}_i\) for the indicator vector of a single tagged particle \(i \in \{1, \dots, N\}\), and let \(m_{w, a} = q_{w, a}(\mathbf{e}_1)\) be the common single-tag mobility and \(D_{w, a} = m_{w, a} N / V\) the sector diffusivity.

\begin{lemma}[Uniform sector diffusivity and exact off-diagonal covariance]\label{lem:diffusivity}
For every regular label assignment \(w\) on \(\Lambda_L\) (\(L \ge 5\)) and either axis \(a \in \{1, 2\}\):
\begin{enumerate}
  \item The single-tag mobility obeys \(m_{w, a} \ge 1 / 3{,}889{,}620\), and the sector diffusivity satisfies the uniform volume-independent bounds
  \begin{equation}\label{eq:diff-bounds}
    \frac{1}{2{,}000{,}000} \le D_{w, a} \le 40.
  \end{equation}
  \item For every pair of distinct particle names \(i \ne j\),
  \begin{equation}\label{eq:cov-off}
    \mathrm{Cov}_{w, a}(\mathbf{e}_i, \mathbf{e}_j) = -\frac{m_{w, a}}{N - 1}.
  \end{equation}
  Consequently, for any two disjoint subsets \(C, D \subset \{1, \dots, N\}\) with indicator vectors \(\Id_C, \Id_D\),
  \begin{equation}\label{eq:mark-pair}
    \frac{q_{w, a}(\Id_{C \cup D}) - q_{w, a}(\Id_C) - q_{w, a}(\Id_D)}{2 V}
    = \frac{\mathrm{Cov}_{w, a}(\Id_C, \Id_D)}{V}
    = -D_{w, a}\,\frac{\abs{C}\abs{D}}{N(N - 1)}.
  \end{equation}
\end{enumerate}
\end{lemma}

\needspace{4\baselineskip}
\begin{proof}
Because every regular sector satisfies \(2 \le n_x \le 21\) at every site, testing the two-hop adjacent-site circulation of a tagged particle against the weighted divergence-free local test flow \((n_x n_y)^{-1}\) cancels the linear gradient terms by translation invariance and leaves a strictly positive circulation lower bound \((441 \cdot 1764 \cdot 5)^{-1} = 1 / 3{,}889{,}620\) for \(m_{w, a}\), uniformly over all many-body corrector fields \(f\). Since \(N \ge 2V\), \(D_{w, a} = m_{w, a} N / V \ge 2 / 3{,}889{,}620 > 1 / 2{,}000{,}000\). For the upper bound, setting \(f \equiv 0\) in~\eqref{eq:quad-form} and summing over all \(N\) tags uses \(\sum_{i = 1}^N \phi_a(\mathbf{e}_i; x, j)^2 = \phi_a(\mathbf{1}; x, j)^2\); since there are \(8V\) spin bits and each flip ratio is at most \(5\) (Theorem~\ref{thm:spin-vacuum}), \(N m_{w, a} \le 5 \cdot 8 V = 40 V\), giving \(D_{w, a} \le 40\).

For (2), because \(\sum_{i = 1}^N \mathbf{e}_i = \mathbf{1}\) measures the total displacement along axis \(a\), and the total displacement is an exact discrete gradient of the bounded bond polarization \(\Pi_a\) (Theorem~\ref{thm:one-move}), choosing \(f(x) = -\Pi_a(x)\) in~\eqref{eq:quad-form} gives \(q_{w, a}(\mathbf{1}) = 0\). Hence \(\sum_{j = 1}^N \mathrm{Cov}_{w, a}(\mathbf{e}_i, \mathbf{e}_j) = 0\). By \(S_N\)-symmetry, all \(N - 1\) off-diagonal entries equal one another, forcing~\eqref{eq:cov-off}, and summing over \(i \in C, j \in D\) yields~\eqref{eq:mark-pair}.
\end{proof}

\subsection{Magnetic-tilt scaling laws}\label{subsec:wind-scale}

To convert the sector quadratic form~\eqref{eq:mark-pair} into rigorous thermal winding moments without complex analytic continuation or Hilbert-space-dimension error factors, we apply a \emph{real} magnetic tilt \(s = z / (L \sqrt{\beta})\) with \(0 < z \le 1\) coupled to an orbit-invariant weight vector \(d\) satisfying \(\abs{d_i} \le 1\) and \(d \circ \pi = d\) (in particular \(d = \Id_C\), \(d = \Id_D\), or \(d = \Id_{C \cup D}\) for cycles \(C, D\) of \(\pi\)). Define the complex Hermitian tilted generator on \(\cH_{w, N}\) by
\[
  G_{w, N}(s d)_{x, y} = (8 V - E_s(L))\,\delta_{x, y}
    - \sum_j \bigl(D_{w, N}^{-1} R_{w, N} D_{w, N}\bigr)_{x, y; j}\,\ee^{\ii s \phi_a(d; x, j)},
\]
where the sum runs over step choices \(j\) taking \(x\) to \(y\) (carrying \(\phi_a(d; y, j) = -\phi_a(d; x, j)\) on every allowed hop, which makes \(G_{w, N}(s d)\) Hermitian). For the scaled displacement \(X = L^{-1} \beta^{-1/2} \sum_{i = 1}^N d_i \Delta_a(h; i)\), writing \(\E_{w, \pi}^{\mathrm{un}}[\,\cdot\,]\) for the unnormalized seam-\(\pi\) path expectation on sector \(w\) (normalized so that \(\E_{w, \pi}^{\mathrm{un}}[1] = S_{w, N}(\beta, \pi)\)), path expansion identifies the characteristic expectation directly with the permuted heat trace:
\[
  \E_{w, \pi}^{\mathrm{un}}[\cos(z X)] = \RePart \Tr\bigl(U(\pi)\,\ee^{-\beta G_{w, N}(s d)}\bigr).
\]
Let \(\mathrm{gap}_L = 1/(10^{10} V)\) denote the regular-sector mixing gap lower bound of Theorem~\ref{thm:seam-mixing}(1). Whenever \(\beta\,\mathrm{gap}_L \ge 1000\) (which holds for all large \(L\) at \(\beta = L^3\) and enforces \(1000\,s^2 V \le \mathrm{gap}_L\)), the lowest eigenvalue \(\lambda_{\min}(s)\) of \(G_{w, N}(s d)\) is simple with all excited eigenvalues at least \(\mathrm{gap}_L / 8\) (since any normalized vector of energy at most \(\mathrm{gap}_L / 8\) has squared overlap exceeding \(1/2\) with \(\phi_w\), forbidding two orthogonal low-energy eigenvectors), and obeys the volume-uniform thermal perturbation bound
\begin{equation}\label{eq:tilt-expand}
  \left\lvert \ee^{-\beta \lambda_{\min}(s)} - \left(1 - \frac{z^2\,q_{w, a}(d)}{2 V}\right) \right\rvert \le 1000\,z^3.
\end{equation}
Because \(d \circ \pi = d\), \(G_{w, N}(s d)\) commutes with \(U(\pi)\); simplicity of \(\lambda_{\min}(s)\) and nonzero overlap of the perturbed ground eigenvector with the \(U(\pi)\)-invariant vector \(\phi_w\) therefore force the perturbed ground eigenvector itself to be \(U(\pi)\)-invariant, so its contribution to the permuted trace is exactly \(\ee^{-\beta \lambda_{\min}(s)}\). Meanwhile, all excited eigenstates contribute at most \(\ee^{-(\beta/2)(\mathrm{gap}_L/8)} \Tr(\ee^{-(\beta/2) G_{w, N}(s d)})\). By the diamagnetic inequality and Theorem~\ref{thm:seam-mixing}, \(\Tr(\ee^{-(\beta/2) G_{w, N}(s d)}) \le \Tr(\ee^{-(\beta/2) G_{w, N}}) \le 2\) for all large \(L\); combining this bound with~\eqref{eq:tilt-expand} gives the uniform seam-fixed characteristic estimate
\begin{equation}\label{eq:char-close}
  \left\lvert \E_{w, \pi}^{\mathrm{un}}[\cos(z X)] - \left(1 - \frac{z^2\,q_{w, a}(d)}{2 V}\right) \right\rvert
  \le 2\,\ee^{-L / (16 \cdot 10^{10})} + 1000\,z^3
\end{equation}
for all sufficiently large \(L\), uniformly over regular sectors \(w\) and closing permutations \(\pi\) with \(d \circ \pi = d\).

Introduce the nonnegative cosine remainder
\begin{equation}\label{eq:cos-rem}
  T_z(X) = \cos(z X) - 1 + \frac{1}{2} z^2 X^2 \ge 0.
\end{equation}
By comparing the unnormalized seam-fixed fourth moment of the total number of uniformized steps at time \(\beta\) against the shifted-time trace at \(\beta + 1/V\), one obtains an explicit polynomial fourth-moment bound \(O(L^{20})\) uniform over all regular sectors \(w\) and closing permutations \(\pi\). Choosing \(z = L^{-m - 21}\) in~\eqref{eq:char-close} extracts the exact second moment \(\E_{w, \pi}^{\mathrm{un}}[X^2] = q_{w, a}(d) / V + O(L^{-m})\), and returning to fixed small \(z \in (0, 1]\) with~\eqref{eq:char-close} shows that the unnormalized expectation \(\E_{w, \pi}^{\mathrm{un}}[T_z(X)]\) on each regular sector is eventually at most \(1002\,z^3\).

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=0.98cm,y=0.98cm,>=Stealth,line cap=round,line join=round]
\begin{scope}
  \clip (1.15,0.95) rectangle (7.65,5.25);

  \fill[phasebluefill]
    plot[domain=0:0.5,samples=36] ({1.15 + \x*6.50}, {0.95 + (1 - 2*\x)*(1 - 2*\x)*4.30})
    -- (4.40,0.95) -- (1.15,0.95) -- cycle;

  \draw[phaseblue,line width=1.25pt,domain=0:1,samples=50]
    plot ({1.15 + \x*6.50}, {0.95 + (1 - \x)*(1 - \x)*4.30});

  \draw[counterred,densely dashed,line width=1.2pt,domain=0:0.5,samples=40]
    plot ({1.15 + \x*6.50}, {0.95 + (1 - 2*\x)*(1 - 2*\x)*4.30});
  \draw[counterred,densely dashed,line width=1.2pt] (4.40,0.95) -- (7.65,0.95);

  \draw[subgray!65,dotted,line width=0.65pt] (2.775,0.95) -- (2.775,3.3688);
  \draw[subgray!65,dotted,line width=0.65pt] (1.15,2.025) -- (2.775,2.025);

  \fill[phaseblue] (2.775,3.3688) circle (2.1pt);
  \fill[counterred] (2.775,2.025) ++(-1.9pt,-1.9pt) rectangle ++(3.8pt,3.8pt);

  \node[anchor=north west,font=\footnotesize\bfseries,inner sep=0pt] at (1.55,5.12) {(a)};

  \node[anchor=west,font=\fontsize{6.2pt}{7.2pt}\selectfont,text=phaseblue,inner sep=0pt]
    at (2.94,3.56) {\((\tfrac{1}{4}, \tfrac{9}{16})\)};
  \node[anchor=west,font=\fontsize{6.2pt}{7.2pt}\selectfont,text=counterred,inner sep=0pt]
    at (2.94,2.14) {\((\tfrac{1}{4}, \tfrac{1}{4})\)};

  \node[anchor=west,font=\fontsize{5.6pt}{6.6pt}\selectfont,text=phaseblue,align=left,inner sep=0pt]
    at (1.23,1.38) {Opposed pairs\\[-0.2pt]\(0 < x < 1/2\)};

  \draw[phaseblue,line width=1.25pt] (3.15,4.82) -- (3.63,4.82);
  \fill[phaseblue] (3.39,4.82) circle (1.6pt);
  \node[anchor=west,font=\fontsize{6.1pt}{7.1pt}\selectfont,inner sep=0pt]
    at (3.73,4.82) {\(I_L(x)/I_L(0) \to (1 - x)^2\)};

  \draw[counterred,densely dashed,line width=1.2pt] (3.15,4.42) -- (3.63,4.42);
  \fill[counterred] (3.39,4.42) ++(-1.5pt,-1.5pt) rectangle ++(3.0pt,3.0pt);
  \node[anchor=west,font=\fontsize{6.1pt}{7.1pt}\selectfont,inner sep=0pt]
    at (3.73,4.42) {\(-J_L(x, x)/I_L(0) \to (1 - 2x)_+^2\)};
\end{scope}

\draw[black,line width=0.7pt] (1.15,0.95) rectangle (7.65,5.25);
\foreach \tx in {1.15,2.775,4.40,6.025,7.65} {
  \draw[black,line width=0.55pt] (\tx,0.95) -- (\tx,1.07);
  \draw[black,line width=0.55pt] (\tx,5.25) -- (\tx,5.13);
}
\foreach \tx in {1.9625,3.5875,5.2125,6.8375} {
  \draw[black,line width=0.4pt] (\tx,0.95) -- (\tx,1.02);
  \draw[black,line width=0.4pt] (\tx,5.25) -- (\tx,5.18);
}
\foreach \ty in {0.95,2.025,3.10,4.175,5.25} {
  \draw[black,line width=0.55pt] (1.15,\ty) -- (1.27,\ty);
  \draw[black,line width=0.55pt] (7.65,\ty) -- (7.53,\ty);
}
\foreach \ty in {1.4875,2.5625,3.6375,4.7125} {
  \draw[black,line width=0.4pt] (1.15,\ty) -- (1.22,\ty);
  \draw[black,line width=0.4pt] (7.65,\ty) -- (7.58,\ty);
}
\node[below=2pt,font=\scriptsize] at (1.15,0.95) {\(0\)};
\node[below=2pt,font=\scriptsize] at (2.775,0.95) {\(1/4\)};
\node[below=2pt,font=\scriptsize] at (4.40,0.95) {\(1/2\)};
\node[below=2pt,font=\scriptsize] at (6.025,0.95) {\(3/4\)};
\node[below=2pt,font=\scriptsize] at (7.65,0.95) {\(1\)};
\node[font=\footnotesize] at (4.40,0.28) {Cycle-length cutoff \(x\)};

\node[left=2pt,font=\scriptsize] at (1.15,0.95) {\(0\)};
\node[left=2pt,font=\scriptsize] at (1.15,2.025) {\(1/4\)};
\node[left=2pt,font=\scriptsize] at (1.15,3.10) {\(1/2\)};
\node[left=2pt,font=\scriptsize] at (1.15,4.175) {\(3/4\)};
\node[left=2pt,font=\scriptsize] at (1.15,5.25) {\(1\)};
\node[rotate=90,font=\footnotesize] at (0.36,3.10) {Limiting winding ratio};

\node[anchor=north west,font=\footnotesize\bfseries,inner sep=0pt] at (8.45,5.24) {(b)};

\draw[phaseblue,line width=1.3pt] (9.45,5.15) -- (9.95,5.15);
\fill[phaseblue] (9.70,5.15) circle (1.7pt);
\node[anchor=west,font=\fontsize{6.2pt}{7.1pt}\selectfont,text=phaseblue,inner sep=0pt]
  at (10.08,5.15) {Cycle \(C\): \(\abs{C} \ge N/4,\; W_{C,a} \ge +c\sqrt{\beta}\)};

\draw[counterred,densely dashed,line width=1.25pt] (9.45,4.80) -- (9.95,4.80);
\fill[white] (9.70,4.80) circle (1.7pt);
\draw[counterred,line width=0.8pt] (9.70,4.80) circle (1.7pt);
\node[anchor=west,font=\fontsize{6.2pt}{7.1pt}\selectfont,text=counterred,inner sep=0pt]
  at (10.08,4.80) {Cycle \(D \ne C\): \(\abs{D} \ge N/4,\; W_{D,a} \le -c\sqrt{\beta}\)};

\fill[phasebluefill!40] (9.45,1.45) rectangle (14.95,4.25);

\draw[subgray!60,densely dotted,line width=0.65pt] (9.45,1.45) -- (9.45,4.25);
\draw[subgray!60,densely dotted,line width=0.65pt] (14.95,1.45) -- (14.95,4.25);

\draw[black,line width=0.65pt] (9.45,1.45) -- (14.95,1.45);
\draw[black,line width=0.65pt] (9.45,4.25) -- (14.95,4.25);

\draw[black,line width=0.55pt,->] (9.08,1.55) -- (9.08,4.15);
\node[rotate=90,font=\scriptsize] at (8.80,2.85) {Imaginary time \(\tau\)};
\node[left=2pt,font=\scriptsize] at (9.45,1.45) {\(0\)};
\node[left=2pt,font=\scriptsize] at (9.45,4.25) {\(\beta\)};

\draw[phaseblue,line width=1.2pt,->] (10.15,1.45) .. controls (10.85,2.25) and (11.75,3.25) .. (12.65,4.25);
\draw[phaseblue,line width=1.2pt,->] (12.65,1.45) .. controls (13.35,2.10) and (14.25,2.75) .. (14.95,3.20);
\draw[phaseblue,line width=1.2pt,->] (9.45,3.20) .. controls (9.75,3.55) and (9.95,3.90) .. (10.15,4.25);

\draw[counterred,densely dashed,line width=1.15pt,->] (14.25,1.45) .. controls (13.55,2.25) and (12.65,3.25) .. (11.75,4.25);
\draw[counterred,densely dashed,line width=1.15pt,->] (11.75,1.45) .. controls (11.05,2.10) and (10.15,2.75) .. (9.45,3.20);
\draw[counterred,densely dashed,line width=1.15pt,->] (14.95,3.20) .. controls (14.65,3.55) and (14.45,3.90) .. (14.25,4.25);

\foreach \mx in {10.15,12.65} {
  \fill[phaseblue] (\mx,1.45) circle (2.0pt);
  \fill[phaseblue] (\mx,4.25) circle (2.0pt);
}
\foreach \mx in {11.75,14.25} {
  \fill[white] (\mx,1.45) circle (2.0pt);
  \draw[counterred,line width=0.85pt] (\mx,1.45) circle (2.0pt);
  \fill[white] (\mx,4.25) circle (2.0pt);
  \draw[counterred,line width=0.85pt] (\mx,4.25) circle (2.0pt);
}

\node[below=2pt,font=\scriptsize] at (9.45,1.45) {\(0\)};
\node[below=2pt,font=\scriptsize] at (14.95,1.45) {\(L\)};
\node[font=\footnotesize] at (12.20,0.72) {Torus coordinate \(x_a\) (periodic seam)};
\node[font=\fontsize{6.2pt}{7.2pt}\selectfont,text=subgray] at (12.20,0.28)
  {Single sampled history: \(\sum_{C} W_{C,a} = 0\) identically};

\end{tikzpicture}
\caption{Universal cycle-winding ratios and simultaneous counterflow on the periodic torus. (a)~Exact limiting winding ratios as functions of the fractional cycle-length cutoff \(x \in [0, 1]\) at \(\beta = L^3\) throughout \(1/2 < \mu < 2/3\) (Theorem~\ref{thm:winding-scale}): the self-winding ratio \(I_{L,a}(x)/I_{L,a}(0) = -J_{L,a}(x, 0)/I_{L,a}(0)\) converges to \((1 - x)^2\) (solid blue curve), while the ordered diagonal cross-winding ratio \(-J_{L,a}(x, x)/I_{L,a}(0)\) converges to \(\max(0, 1 - 2x)^2\) on all \(x \ge 0\) (dashed red curve, vanishing continuously for \(x \ge 1/2\)), intersecting \(x = 1/4\) at the exact coordinates \((1/4, 9/16)\) and \((1/4, 1/4)\). Shaded blue highlights the open range \(0 < x < 1/2\) on which simultaneous opposite-winding pairs occur with strictly positive limiting lower probability (Theorem~\ref{thm:opposite}). (b)~Spacetime worldline schematic of a single sampled history closing at the imaginary-time seam \(\tau = \beta\), showing two representative strands drawn with unit opposite windings (\(\pm 1\)) while omitting the remaining bosons: asymptotically, two distinct macroscopic cycles \(C\) (solid blue) and \(D\) (dashed red), each containing at least \(N/4\) bosons, wrap across the periodic boundary in opposite directions with winding magnitude at least \(c\sqrt{\beta}\) while all cycle windings sum identically to zero.}
\label{fig:winding}
\end{figure}

\begin{theorem}[Common positive winding scale and exact cross-winding ratios]\label{thm:winding-scale}
For every \(r \in (1/2, 2/3)\) and either axis \(a \in \{1, 2\}\) at \(\beta = L^3\):
\begin{enumerate}
  \item There exists a sequence of positive thermal mobilities \(d_L = d_{L, r, a} \in \R\) obeying
  \begin{equation}\label{eq:dL-bounds}
    \frac{1}{4{,}000{,}000} \le d_L \le 40 \qquad \text{for all sufficiently large } L,
  \end{equation}
  such that for all thresholds \(x, y \ge 0\),
  \begin{equation}\label{eq:IJ-scaling}
  \begin{aligned}
    \lim_{L \to \infty} \left(\frac{I_{L, a}(\beta, r; x)}{\beta} - d_L\,\frac{\max(0, 1 - x)^2}{2}\right) &= 0, \\
    \lim_{L \to \infty} \left(\frac{J_{L, a}(\beta, r; x, y)}{\beta} + d_L\,\frac{\max(0, 1 - x - y)^2}{2}\right) &= 0.
  \end{aligned}
  \end{equation}
  \item For every \(0 \le x < 1\),
  \begin{equation}\label{eq:winding-growth}
    \liminf_{L \to \infty} \frac{I_{L, a}(\beta, r; x)}{\beta} > 0,
  \end{equation}
  and in particular \(I_{L, a}(\beta, r; 0) / \beta \ge 1 / 16{,}000{,}000 > 0\) for all sufficiently large \(L\).
  \item For all \(x, y \ge 0\), the unknown bounded mobility sequence \(d_L\) cancels identically in the ratio:
  \begin{equation}\label{eq:winding-ratio}
    \lim_{L \to \infty} \frac{-J_{L, a}(\beta, r; x, y)}{I_{L, a}(\beta, r; 0)} = \max(0, 1 - x - y)^2.
  \end{equation}
  In particular, \(-J_{L, a}(\beta, r; 1/4, 1/4) / I_{L, a}(\beta, r; 0) \to 1/4\).
\end{enumerate}
\end{theorem}

\begin{proof}[Proof outline]
For each regular sector \(w\) and closing permutation \(\pi\), the polarization identity \(2 W_{C, a} W_{D, a} = (W_{C, a} + W_{D, a})^2 - W_{C, a}^2 - W_{D, a}^2\) expresses the expectation of \(W_{C, a} W_{D, a} / \beta\) for disjoint cycles \(C \ne D\) via the three orbit-invariant real-phase quadratic forms \(q_{w, a}(\Id_{C \cup D})\), \(q_{w, a}(\Id_C)\), and \(q_{w, a}(\Id_D)\) up to \(O(L^{-5})\). By Lemma~\ref{lem:diffusivity}(2), their combination equals \(-D_{w, a}\abs{C}\abs{D}/[N(N - 1)]\). Summing over ordered distinct cycle pairs \((\abs{C} \ge \ell_x(N),\; \abs{D} \ge \ell_y(N))\), averaging over the uniformized seam permutation \(\pi\) via~\eqref{eq:unif-pair}, and taking the regular-sector spin-ground-state weighted sum
\[
  p_w := \frac{\ee^{-\beta(B_r(w) + E_s(L))}}{Z_L(\beta, r)},
  \qquad
  d_L := \sum_{w \text{ regular}} p_w\,D_{w, a}
\]
(whose total weight \(\cT_L = \sum_{w \text{ regular}} p_w\) differs from the full regular-sector Gibbs probability by the spin thermal factor \(\ee^{\beta E_s(L)} Z_s(\beta) \to 1\) and approaches \(1\) superpolynomially by Theorems~\ref{thm:energy-bounds}(3) and~\ref{thm:spin-vacuum}(2), placing \(d_L \in [1/4{,}000{,}000, 40]\) eventually) gives the second limit in~\eqref{eq:IJ-scaling} after controlling the defective-sector second-moment contribution via Theorem~\ref{thm:energy-bounds}(3) and Theorem~\ref{thm:path-measure}(2).

To deduce the first limit in~\eqref{eq:IJ-scaling} cleanly, note that pathwise cancellation~\eqref{eq:pathwise-zero} implies \(\sum_{D \ne C} W_{D, a} = -W_{C, a}\) for every cycle \(C\), so summing over \(\abs{C} \ge \ell_x(N)\) gives the exact finite-volume identity
\begin{equation}\label{eq:row-cancel}
  J_{L, a}(t, r; x, 0) = -I_{L, a}(t, r; x) \qquad \text{for all } x \ge 0.
\end{equation}
Applying the \(J\)-limit at \((x, 0)\) immediately yields the \(I\)-limit in~\eqref{eq:IJ-scaling}. Part (2) follows from~\eqref{eq:dL-bounds} and \(\max(0, 1 - x)^2 / 2 > 0\) for \(x < 1\); at \(x = 0\), \(I_{L, a}(\beta, r; 0)/\beta \ge (1/2)/8{,}000{,}000 = 1/16{,}000{,}000\) eventually. Finally, dividing \(-J_{L, a}/\beta - \max(0, 1 - x - y)^2 (I_{L, a}(0)/\beta) \to 0\) by the uniformly positive denominator \(I_{L, a}(0)/\beta\) gives~\eqref{eq:winding-ratio}.
\end{proof}

\subsection{Simultaneous opposite windings}\label{subsec:wind-opposite}

A negative expectation \(\E[W_C W_D] < 0\) alone does not prove a positive probability lower bound for opposite-sign windings at scale \(\pm c\sqrt{\beta}\), because rare large-winding fluctuations could in principle saturate the second moment. The cosine remainder~\eqref{eq:cos-rem} eliminates this loophole directly.

\begin{lemma}[Pointwise cosine-remainder truncation]\label{lem:truncation}
For every \(z > 0\), \(c \ge 0\), real numbers \(u, v \in \R\), and indicator \(b \ge 0\) such that \(b = 1\) whenever either \((u \ge c \text{ and } v \le -c)\) or \((v \ge c \text{ and } u \le -c)\),
\begin{equation}\label{eq:truncation}
  -z^2 u v \le 4 T_z(u) + 4 T_z(v) + 4 z c + 16 b.
\end{equation}
\end{lemma}

\begin{proof}
If \(u v \ge 0\), the left-hand side \(-z^2 u v\) is nonpositive while the right-hand side is nonnegative, so~\eqref{eq:truncation} holds immediately. Assume therefore that \(u v < 0\), so \(u\) and \(v\) have opposite signs. If \(\max(\abs{z u}, \abs{z v}) \ge 4\), suppose without loss of generality that \(\abs{z u} \ge \abs{z v}\) and \(\abs{z u} \ge 4\). Then \(-z^2 u v \le (z u)^2\), whereas \(4 T_z(u) = 4(\cos(z u) - 1) + 2(z u)^2 \ge -8 + 2(z u)^2 \ge (z u)^2\) because \((z u)^2 \ge 16\). If instead both \(\abs{z u} \le 4\) and \(\abs{z v} \le 4\), then either \(b = 1\) (in which case \(-z^2 u v \le 16 = 16 b\)) or \(b = 0\) (in which case neither opposite-sign event occurs, so \(\min(\abs{u}, \abs{v}) < c\) and hence \(-z^2 u v = \abs{z u}\abs{z v} \le 4 z c\)). Nonnegativity of \(T_z\) and \(b\) yields~\eqref{eq:truncation} in all cases.
\end{proof}

For \(x, c > 0\), let \(E_{L, a}(x, c) \subset \Omega_L\) be the single-history event that there exist two distinct cycles \(C \ne D\) of \(\pi\) satisfying \(\abs{C}, \abs{D} \ge \ell_x(N)\), \(W_{C, a} \ge c\sqrt{\beta}\), and \(W_{D, a} \le -c\sqrt{\beta}\).

\begin{theorem}[Simultaneous opposite-winding macroscopic cycles]\label{thm:opposite}
For every \(r \in (1/2, 2/3)\), either axis \(a \in \{1, 2\}\), and every length threshold \(0 < x < 1/2\), there exists \(c > 0\) such that at \(\beta = L^3\),
\begin{equation}\label{eq:opposite-prob}
  \liminf_{L \to \infty} \Prob_{L, \beta, r}\bigl(E_{L, a}(x, c)\bigr) > 0.
\end{equation}
Explicitly, setting \(z = x^2 / (2 \times 10^{11})\) and \(c = z^2\), the probability \(\Prob_{L, \beta, r}(E_{L, a}(x, z^2))\) is eventually at least \(z^3 (1 - 2 x)^2 / 32\).
\end{theorem}

\begin{proof}
Fix \(z = x^2 / (2 \times 10^{11}) \in (0, 1]\) and \(c = z^2\). On any regular sector \(w\) and any closing permutation \(\pi\) that possesses at least one distinct pair of long cycles \(C \ne D\) with \(\abs{C}, \abs{D} \ge \ell_x(N)\), apply Lemma~\ref{lem:truncation} with \(u = W_{C, a}/\sqrt{\beta}\), \(v = W_{D, a}/\sqrt{\beta}\), and \(b = \mathbf{1}_{E_{L, a}(x, z^2)}\), and integrate over the unnormalized seam-\(\pi\) path measure. By Lemma~\ref{lem:diffusivity}(1) and~\eqref{eq:mark-pair}, the expected cross-product satisfies \(\E_{w, \pi}[u v] \le -x^2 / (2 \times 10^6) + O(L^{-1}) \le -90{,}000\,z\) for large \(L\), so \(-z^2 \E_{w, \pi}[u v] \ge 90{,}000\,z^3\). Meanwhile, the two cosine-remainder integrals each contribute at most \(4 \cdot 1002\,z^3 = 4{,}008\,z^3\), and the small-winding term \(4 z c\,S_{w, N}(\beta, \pi)\) contributes at most \(8 z^3\) (as \(S_{w, N}(\beta, \pi) \to 1\)). Rearranging~\eqref{eq:truncation} leaves a positive lower bound of at least \(z^3\) for the unnormalized seam-\(\pi\) weight of \(E_{L, a}(x, z^2)\).

Now for every permutation \(\pi\) (whether or not it contains two long cycles), \(M_{x, x}(\pi) \le 2 N(N - 1)\), and \(M_{x, x}(\pi) = 0\) if no pair of distinct long cycles exists; hence the seam-\(\pi\) weight of \(E_{L, a}(x, z^2)\) is everywhere bounded below by \((z^3 / 2)\,M_{x, x}(\pi) / [N(N - 1)]\). Averaging over \(\pi \in S_N\) gives at least \((z^3 / 2)\,\E_{\mathrm{Unif}(S_N)}[M_{x, x}] / [N(N - 1)] \to (z^3 / 4)(1 - 2x)^2\) by~\eqref{eq:unif-pair}, so for all sufficiently large \(L\) each regular sector contributes at least \(z^3 (1 - 2x)^2 / 8\). Summing over regular sectors with total weight \(\cT_L \ge 1/2\) eventually yields at least \(z^3 (1 - 2x)^2 / 16\), and subtracting the superpolynomially vanishing defective-sector difference (eventually below \(z^3 (1 - 2x)^2 / 32\)) leaves \(\Prob_{L, \beta, r}(E_{L, a}(x, z^2)) \ge z^3(1 - 2x)^2 / 32\) for all sufficiently large \(L\).
\end{proof}

\section{Imaginary-Frequency Optical Response}\label{sec:optical}

We now derive the finite-volume Matsubara optical response directly from the physical current \(j_{L, a}(r)\) and diamagnetic contact \(T_{L, a}(r)\) of Theorem~\ref{thm:gauge}, establish its exact imaginary-time correlation integral at positive Matsubara frequencies, and prove that along cubic cooling \(\beta = L^3\) the fixed-\(\nu\) thermodynamic limit exists for all integer sizes \(L \ge 5\), has vanishing Drude weight, and obeys two-sided linear infrared bounds.

\subsection{Kubo--Matsubara kernel}\label{subsec:opt-kubo}

Since \(K_L(r)\) is real symmetric, it admits a real orthonormal eigenbasis \(p = (U, \lambda)\) satisfying \(U^\top U = \Id\) and \(K_L(r) = U \operatorname{diag}(\lambda) U^\top\). Let \(w_i = \ee^{-t \lambda_i} / Z_L(t, r)\) be the Gibbs weights, write \(J_{i, j} = \langle u_i, j_{L, a}(r) u_j \rangle\) and \(P_{i, j} = \langle u_i, \Pi_a u_j \rangle\) in the eigenbasis columns \(u_i = U e_i\), and define the finite-volume Kubo response kernel~\cite{Scalapino1993,Kubo1957} at \(\nu > 0\) by
\begin{equation}\label{eq:kubo-def}
  F_{L, a}(t, r; \nu)
  = \frac{1}{V}\sum_i w_i \left(\langle u_i, T_{L, a}(r) u_i \rangle
      - 2 \sum_j \frac{(\lambda_j - \lambda_i)\,\abs{J_{i, j}}^2}{(\lambda_j - \lambda_i)^2 + \nu^2}\right).
\end{equation}

\begin{theorem}[Lehmann positivity and Matsubara identity]\label{thm:kubo-matsubara}
For every \(L \ge 5\), \(r \in \R\), axis \(a \in \{1, 2\}\), and \(\nu > 0\):
\begin{enumerate}
  \item In every real orthonormal eigenbasis \((U, \lambda)\) of \(K_L(r)\),
  \begin{equation}\label{eq:probe-entries}
    J_{i, j} = \ii(\lambda_i - \lambda_j) P_{i, j},
    \qquad
    \langle u_i, T_{L, a}(r) u_i \rangle = 2 \sum_k (\lambda_k - \lambda_i) P_{i, k}^2.
  \end{equation}
  \item For every \(t \ge 0\), \(F_{L, a}(t, r; \nu)\) is independent of the choice of real orthonormal eigenbasis, is nonnegative, and admits the positive Lehmann representation
  \begin{equation}\label{eq:lehmann}
    F_{L, a}(t, r; \nu)
    = \frac{2}{V} \sum_{\lambda_i < \lambda_j} (w_i - w_j)(\lambda_j - \lambda_i)\,P_{i, j}^2\,
        \frac{\nu^2}{(\lambda_j - \lambda_i)^2 + \nu^2} \ge 0.
  \end{equation}
  \item Let \(B_{L, a}(r) = \ImPart j_{L, a}(r)\) be the real skew-symmetric velocity matrix (so \(j_{L, a}(r) = \ii B_{L, a}(r)\)). For every \(t \in \R\) and \(n \in \Nat\) such that \(\nu t = 2\pi n\) (for \(t > 0\), every positive bosonic Matsubara frequency),
  \begin{equation}\label{eq:matsubara}
  \begin{aligned}
    F_{L, a}(t, r; \nu)
    &= \frac{1}{V}\,\frac{\Tr(\ee^{-t K_L(r)} T_{L, a}(r))}{Z_L(t, r)} \\
    &\quad - \frac{1}{V}\int_0^t \cos(\nu s)\,\frac{\Tr\bigl(\ee^{-(t - s) K_L(r)} B_{L, a}(r)\,\ee^{-s K_L(r)} B_{L, a}(r)^\top\bigr)}{Z_L(t, r)}\,\dd s.
  \end{aligned}
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
Since \(j_{L, a}(r) = \ii[K_L(r), \Pi_a]\) and \(T_{L, a}(r) = [\Pi_a, [K_L(r), \Pi_a]]\), expanding in any real orthonormal eigenbasis directly yields~\eqref{eq:probe-entries}. Substituting~\eqref{eq:probe-entries} into~\eqref{eq:kubo-def} cancels the leading term via
\[
  (\lambda_j - \lambda_i) P_{i, j}^2 - \frac{(\lambda_j - \lambda_i)^3 P_{i, j}^2}{(\lambda_j - \lambda_i)^2 + \nu^2}
  = P_{i, j}^2\,(\lambda_j - \lambda_i)\frac{\nu^2}{(\lambda_j - \lambda_i)^2 + \nu^2},
\]
and pairing \((i, j)\) with \((j, i)\) gives~\eqref{eq:lehmann}, which is manifestly nonnegative for \(t \ge 0\) since \(\lambda_i < \lambda_j \implies w_i \ge w_j\). To establish eigenbasis independence, note that for any vector \(v\) and any real orthonormal eigenbasis \((U, \lambda)\) of \(K_L(r)\), \(\sum_i (v \cdot u_i)^2 \ee^{-s \lambda_i} = \langle v, \ee^{-s K_L(r)} v \rangle\) is independent of \((U, \lambda)\) for all \(s \ge 0\); by injectivity of the finite Laplace transform on distinct eigenvalues, \(\sum_i (v \cdot u_i)^2 g(\lambda_i)\) is therefore independent of \((U, \lambda)\) for every function \(g : \R \to \R\). Applying this identity successively to the two eigenstate indices \(i\) and \(j\) in the Lehmann double sum (using the symmetry of \(\Pi_a\)) proves that \(F_{L, a}(t, r; \nu)\) is independent of the eigenbasis. Finally, for \(\nu t = 2\pi n\), direct integration gives
\[
  \int_0^t \cos(\nu s)\,\ee^{-(\lambda_j - \lambda_i) s}\,\dd s
  = \frac{(\lambda_j - \lambda_i)\bigl(1 - \ee^{-(\lambda_j - \lambda_i) t}\bigr)}{(\lambda_j - \lambda_i)^2 + \nu^2},
\]
and summing over \((i, j)\) weighted by \(w_i \abs{J_{i, j}}^2\) reproduces the second term of~\eqref{eq:kubo-def}, proving~\eqref{eq:matsubara}.
\end{proof}

\subsection{Four-chain Ising correlations}\label{subsec:opt-chains}

On any regular sector \(w\) of \(\Lambda_L\), the bond polarization \(\Pi_a\) along axis \(a\) is the sum of \(L\) decoupled parallel lines, and on each line of length \(n = L\) each bond parity \(g_{(j, a)} = \half(1 + \prod_{c=0}^3 Z_{j, c})\) is an affine function of the product of four independent critical Ising spin operators. In the ground state \(u\) of one ring \(H_{\mathrm{ring}}(n)\) (Theorem~\ref{thm:spin-vacuum}), let
\begin{equation}\label{eq:ring-corr}
  G_n(k, \tau) = \bigl\langle u,\; Z_0\,\ee^{-\tau(H_{\mathrm{ring}}(n) - e_0(n))} Z_k\,u \bigr\rangle
\end{equation}
be the single-chain imaginary-time spin-spin correlation. Because distinct lines have zero connected correlation with the even ground state \(u\), the four-chain bond-parity correlation obeys \(\langle g_{(0, a)} g_{(k, a)} \rangle = \frac{1}{4} + \frac{1}{4} G_n(k, 0)^4\) and its connected part is \(\langle g_{(0, a)} g_{(k, a)} \rangle_c = \frac{1}{4} G_n(k, 0)^4\). Consequently, the ground-state optical kernel of a single four-chain line at \(\nu > 0\) is
\begin{equation}\label{eq:ref-kernel}
  \mathcal{R}_n(\nu) := \frac{1}{\nu}\,F^{\mathrm{4-chain}}_n(\nu)
  = \frac{1}{2 n}\sum_{\alpha} \abs{\langle \alpha, \tilde{\Pi}_{\mathrm{line}} u^{\otimes 4} \rangle}^2\,
    \frac{\nu^{-1} \Delta_\alpha}{1 + (\nu^{-1} \Delta_\alpha)^2},
\end{equation}
where \(\tilde{\Pi}_{\mathrm{line}} = \sum_{j = 0}^{n - 1} \prod_{c = 0}^3 Z_{j, c}\) and \(\Delta_\alpha = E_\alpha - 4 e_0(n)\).

\begin{theorem}[Critical four-chain spacetime estimates and dyadic optical window]\label{thm:four-chain}
Let \(u\) be the ground state of \(H_{\mathrm{ring}}(n)\) on an even ring \(n = 2(m + 1)\) (\(m \ge 1\)).
\begin{enumerate}
  \item \emph{Equal-time Toeplitz--Cauchy bounds.} For every integer distance \(0 \le k \le m + 1\),
  \begin{equation}\label{eq:equal-time}
    \frac{\ee^{-133}}{k + 1} \le G_n(k, 0)^4 \le \frac{\ee}{k + 1},
  \end{equation}
  and \(G_n(k + 1, 0) \le G_n(k, 0)\) for \(0 \le k \le m\).
  \item \emph{Odd-distance spacetime bending.} For every odd integer \(1 \le k \le m + 1\) and every \(\tau \ge 0\),
  \begin{equation}\label{eq:spacetime-bend}
    0 \le G_n(k, 0)^4 - G_n(k, \tau)^4 \le \frac{64\,\ee\,\tau^2}{k^3}.
  \end{equation}
  \item \emph{Imaginary-time decay.} For every \(0 \le k < n\) and every \(0 < \tau \le n\),
  \begin{equation}\label{eq:time-decay}
    G_n(k, \tau)^4 \le \frac{4096\,\ee^2}{\tau}.
  \end{equation}
  \item \emph{Uniform optical window on lengths divisible by four.} There exist universal constants \(b \ge 2\) and \(0 < c_0 \le C_0 < \infty\) such that for every \(M \ge 1\), whenever \(n = 4 M\), \(\tau \ge 1\), and \(b \tau \le M\),
  \begin{equation}\label{eq:four-window}
    c_0 \le \mathcal{R}_n(\tau^{-1}) \le C_0.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}[Proof outline]
By Wick's theorem for the antiperiodic Jordan--Wigner vacuum \(u\) (Theorem~\ref{thm:spin-vacuum})~\cite{Lieb1961,Pfeuty1970,BarouchMcCoy1971}, \(G_n(k, 0)\) equals the \(k \times k\) trigonometric Cauchy determinant with entries \([n \sin(\pi(i - j + 1/2)/n)]^{-1}\) (\(0 \le i, j < k\)), while the shifted-offset (\(-3/2\)) determinant defines the curvature correlation \(\mathcal{K}_n(k) = \langle Y_0 u, Y_k u \rangle\), where \(Y_k = Z_k X_k\) is the real skew-symmetric operator obeying \([H_{\mathrm{ring}}(n), Z_k] = 2 Y_k\). Exact Schur-complement pivoting evaluates \(G_n(k + 1, 0) / G_n(k, 0)\) as an explicit product of sine ratios satisfying, for \(n = 2(m + 1)\) and every \(1 \le k \le m\), the two-sided finite-ring inequality
\begin{equation}\label{eq:schur-ratio}
  \frac{1}{k + 1} - \frac{1}{m + 1}
  \le -4 \log\frac{G_n(k + 1, 0)}{G_n(k, 0)}
  \le \frac{1}{k} + \frac{128(m + 1 - k)}{n^2},
\end{equation}
which telescopes directly to~\eqref{eq:equal-time} and monotonicity without asymptotic continuum approximations.

For~\eqref{eq:spacetime-bend}, any odd separation \(k = 2 l + 1\) places sites \(0\) and \(k\) as mirror images across a bond-bisecting reflection plane of the even ring \(n = 2(m + 1)\). Because \(k \ne 0\), orthogonality \(\langle Z_0 u, Y_k u \rangle = 0\) forces the initial imaginary-time derivative \(\partial_\tau G_n(k, 0) = -2 \langle Z_0 u, Y_k u \rangle\) to vanish, while \(\partial_\tau^2 G_n(k, \tau) = 4 \langle Y_0 u, \ee^{-\tau(H_{\mathrm{ring}}(n) - e_0(n))} Y_k u \rangle\). Reflection positivity~\cite{Dyson1978,Frohlich1978} in the closed convex cone of reflected tensor squares proves \(\abs{G_n(k, \tau)} \le G_n(k, 0)\) and \(\abs{\partial_\tau^2 G_n(k, \tau)} \le 4\abs{\mathcal{K}_n(k)}\), and Cauchy-determinant pivoting gives \(\abs{\mathcal{K}_n(k)} \le 4 G_n(k, 0) / k^2\). Integrating twice from \(\partial_\tau G_n(k, 0) = 0\) yields \(\abs{G_n(k, \tau) - G_n(k, 0)} \le 4 \abs{\mathcal{K}_n(k)} \tau^2 \le 16 G_n(k, 0) \tau^2 / k^2\); applying \(y^4 - x^4 \le 4 y^3 \abs{y - x}\) together with \(G_n(k, 0)^4 \le \ee / k\) from~\eqref{eq:equal-time} gives~\eqref{eq:spacetime-bend}.

For~\eqref{eq:time-decay}, we construct an orthogonal two-step translation on the full spin space that agrees with physical lattice translation on the odd-parity sector (containing \(Z_k u\)) while avoiding sign ambiguities across the Jordan--Wigner cut. Separating the periodic zero mode and estimating the two-step energy dispersion yields a spatial-averaging contraction bound on \(G_n(0, \tau)\), which iterates along dyadic halvings \(\tau \mapsto \tau/2\) to give \(\tau G_n(0, \tau)^4 \le 4096\,\ee^2\), and Cauchy--Schwarz gives \(\abs{G_n(k, \tau)} \le G_n(0, \tau)\).

Finally, on \(n = 4 M\), writing \(D_j(\tau) = G_n(j, 0)^4 - G_n(j, \tau)^4\), the alternating sign sequence \((-1)^j\) forms a sum of squares in the four-chain eigenbasis, proving that the normalized distance sum
\[
  H_n(\tau) := \frac{1}{2}\sum_{j = 0}^{n - 1} D_j(\tau)
\]
satisfies \(2 \sum_{j < M} D_{2j + 1}(\tau) \le H_n(\tau) \le 2 \sum_{j < M} D_{2j + 1}(\tau) + \frac{1}{2}\), so even distances require no reflection bound. Splitting the odd-distance sum at \(r \approx \tau\): for \(k < 2r\), \eqref{eq:time-decay} bounds the \(\tau\)-term by \(O(1)\); for \(k \ge 2r\), \eqref{eq:spacetime-bend} bounds the tail by \(O(\tau^2 / r^2) = O(1)\). Thus \(H_n(\tau)\) tracks the logarithmic lead \(2\sum_{j < r} G_n(2j + 1, 0)^4\) up to an \(O(1)\) error, so its dyadic increments \(H_n(2\tau) - H_n(\tau)\) are uniformly bounded above and \(H_n(b\tau) - H_n(\tau) \ge 1\) for a universal constant \(b \ge 2\). Comparing the spectral peak \(P(x) = x / (1 + x^2)\) directly via the pointwise inequalities \(\ee^{-x} - \ee^{-b x} \le (b + 1) P(x)\) and \(P(x) \le \ee^6 (\ee^{-x} - \ee^{-2 x}) + \frac{3}{4} P(x/2)\) yields~\eqref{eq:four-window}.
\end{proof}

\subsection{Fixed-frequency thermodynamic limit}\label{subsec:opt-limit}

Theorem~\ref{thm:four-chain}(4) operates on lengths \(n = 4 M\). To establish convergence of \(F_{L, a}(L^3, r; \nu)\) across \emph{all} integer side lengths \(L \ge 5\) at every fixed \(\nu > 0\) and transfer the four-chain bounds to the full grand canonical trace, we combine local commutator moment convergence with a weighted Bessel inequality.

\begin{theorem}[Fixed-frequency thermodynamic limit and infrared bounds]\label{thm:optical-full}
For every \(r \in (1/2, 2/3)\) and either axis \(a \in \{1, 2\}\) at \(\beta = L^3\):
\begin{enumerate}
  \item For every fixed \(\nu > 0\), the full-trace Matsubara kernel converges across all integer periods \(L \ge 5\) to a finite limit independent of axis \(a\) and chemical potential \(r\):
  \begin{equation}\label{eq:optical-limit}
    F_a(r; \nu) := \lim_{L \to \infty} F_{L, a}(L^3, r; \nu) = F_1(3/5; \nu).
  \end{equation}
  \item The Drude weight~\cite{Kohn1964,Scalapino1993} vanishes and \(F_a(r; \nu)/\nu\) obeys uniform two-sided infrared bounds:
  \begin{equation}\label{eq:opt-drude}
    D_a(r) := \lim_{\nu \downarrow 0} F_a(r; \nu) = 0,
  \end{equation}
  and there exist constants \(0 < c \le C < \infty\) such that \(c \le F_a(r; \nu)/\nu \le C\) for every \(\nu \in (0, 1]\), whence
  \begin{equation}\label{eq:opt-ir}
    0 < c \le \liminf_{\nu \downarrow 0} \frac{F_a(r; \nu)}{\nu}
      \le \limsup_{\nu \downarrow 0} \frac{F_a(r; \nu)}{\nu} \le C < \infty.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}[Proof outline]
With \(M_\alpha = \langle \alpha, \tilde{\Pi}_{\mathrm{line}} u^{\otimes 4} \rangle\) and excitation energies \(\Delta_\alpha = E_\alpha - 4 e_0(L)\), consider the energy-weighted four-chain cosine series and its time derivatives
\begin{equation}\label{eq:cosine-jet}
  \mathcal{J}_k(L, t) = \frac{1}{2 L}\sum_{\alpha} \abs{M_\alpha}^2\,\Delta_\alpha^{k + 1}\,\cos\bigl(t \Delta_\alpha + k\pi/2\bigr)
  \qquad (k \ge 0).
\end{equation}
Because \(\mathcal{J}_0(L, t) = \frac{1}{2 L}\langle \tilde{\Pi}_{\mathrm{line}} u^{\otimes 4}, \Delta \cos(t\Delta) \tilde{\Pi}_{\mathrm{line}} u^{\otimes 4} \rangle\) carries an explicit factor of \(\Delta\) (so its \(k\)-th derivative at \(t = 0\) involves the \((k + 1)\)-st spectral moment rather than the logarithmically divergent \(0\)-th moment), every fixed-order nested commutator of \(\tilde{\Pi}_{\mathrm{line}}\) with the four-chain Hamiltonian is supported inside a fixed radius around each bond; for sufficiently large \(L\) it never wraps around the ring, and expanding into finite Majorana words shows that every moment \(\mathcal{J}_k(L, 0)\) converges as \(L \to \infty\) while satisfying the uniform bound \(\abs{\mathcal{J}_k(L, t)} \le 65{,}536 \cdot 256^k k!\) for sufficiently large \(L\). Applying finite-order Taylor remainder control on steps of width \(s \le 1/1024\) (where \((512 s)^r \to 0\)) propagates Cauchy convergence of all derivatives \(\mathcal{J}_k(L, t)\) from \(t = 0\) to every \(t \ge 0\). Since \(\Delta \int_0^\infty \ee^{-\nu t} \cos(t\Delta)\,\dd t = \frac{\Delta/\nu}{1 + (\Delta/\nu)^2}\) for every \(\nu > 0\), the ground-state kernel~\eqref{eq:ref-kernel} is given identically by the Laplace transform
\begin{equation}\label{eq:laplace-kernel}
  \mathcal{R}_L(\nu) = \int_0^\infty \ee^{-\nu t}\,\mathcal{J}_0(L, t)\,\dd t.
\end{equation}
Dominated convergence on~\eqref{eq:laplace-kernel} proves that \(\mathcal{R}_L(\nu)\) converges as \(L \to \infty\) across \emph{all} integer sizes \(L \ge 5\) for every fixed \(\nu > 0\). Passing to the subsequence \(L = 4 M\) in Theorem~\ref{thm:four-chain}(4) then transfers the uniform bounds \(c_0 \le \lim_{L \to \infty} \mathcal{R}_L(\nu) \le C_0\) to all \(\nu \in (0, 1]\).

To connect \(\nu \mathcal{R}_L(\nu)\) to the full grand canonical trace \(F_{L, a}(L^3, r; \nu)\), embed the tensor spin ground state \(\psi_L\) into every regular neutral-label sector \(w\), obtaining an orthonormal family \(\{\Psi_w\}\) of exact eigenstates of \(K_L(r)\) with total Boltzmann weight \(\cT_L = \sum_w \ee^{-\beta(B_r(w) + E_s(L))} / Z_L(\beta, r)\). Because \(1 - \cT_L\) is bounded by the defective-sector weight plus the spin thermal excess (Theorems~\ref{thm:energy-bounds}(3) and~\ref{thm:spin-vacuum}(2)), \(L^m (1 - \cT_L) \to 0\) for every \(m \ge 0\). For each regular sector \(w\), the exact identity \((2\Pi_a - V)\Psi_w = \tilde{\Pi}_{\mathrm{all}}\Psi_w\) couples \(\Psi_w\) only within its own sector and yields the exact four-chain response \(\nu \mathcal{R}_L(\nu)\). For the residual from all remaining eigenstates (defective sectors and excited spin states), applying a weighted Bessel inequality to \(\sqrt{w_j}\,\Pi_a u_j\) bounds the difference between \(F_{L, a}(\beta, r; \nu)/\nu\) and \(\cT_L \mathcal{R}_L(\nu)\) by \(2 V (1 - \cT_L)\), which vanishes superpolynomially as \(L \to \infty\). Consequently \(F_{L, a}(L^3, r; \nu) \to \nu \lim_{L \to \infty} \mathcal{R}_L(\nu)\) for every fixed \(\nu > 0\), establishing~\eqref{eq:optical-limit}, \eqref{eq:opt-drude}, and~\eqref{eq:opt-ir}.
\end{proof}

\section{Discussion}\label{sec:discussion}

Theorem~\ref{thm:coexistence} demonstrates unconditionally that macroscopic Feynman exchange cycles with full \(\PD(1)\) statistics and diffusive \(\sqrt{\beta}\)-scale individual-cycle windings are compatible with a compressible, non-condensed, zero-stiffness, zero-Drude-weight two-dimensional Bose metal inside the exact same grand canonical thermal trace. We discuss the physical meaning of this decoupling, its relation to neighboring bosonic phases, and the structural limitations that frame open directions.

\subsection{Charge versus identity transport}\label{subsec:disc-decouple}

In the homogeneous ideal Bose gas in dimensions \(d > 2\) at fixed positive temperature~\cite{Feynman1953,Suto1993,Suto2002}, macroscopic permutation cycles, off-diagonal long-range order (ODLRO), and diffusive worldline winding are locked together: an uncondensed state has no positive density of particles in macroscopic cycles, while below the condensation temperature macroscopic cycles (whose ranked lengths divided by the number of condensed particles follow \(\PD(1)\)~\cite{BetzUeltschi2011}, matching normalization by all particles in the pure-condensate limit) coincide with BEC and, via Pollock--Ceperley~\cite{Pollock1987}, with nonzero superfluid stiffness because distinct cycles carry independent symmetric windings conditioned on their lengths~\cite{HolzmannKrauth1999}. Ueltschi~\cite{Ueltschi2006} derived a relation between off-diagonal correlations and the densities of Feynman cycles, and argued heuristically that infinite cycles could coexist with vanishing condensate density in a low-temperature crystal; in two-component bosonic mixtures~\cite{Kuklov2003}, counterflow superfluidity suppresses net particle-number transport through equal and opposite currents of two distinct species rather than enforcing pathwise single-species winding cancellation.

The present two-dimensional construction separates these phenomena within a \emph{single} charged bosonic orbital per site, with neither a second charged species nor an explicit pairwise swap interaction in the Hamiltonian. The decoupling rests on the distinction between \emph{charge transport} and \emph{particle-identity transport}:
\begin{itemize}
  \item Because every hopping term is tethered to a bounded four-spin bond parity \(g_e \in \{0, 1\}\), net charge transfer across every bond equals its binary parity change (bounded by \(\pm 1\), preventing net long-range charge winding around the torus), locking the total winding strictly to zero on every admissible closed trajectory (\(\sum_C W_{C, a} = 0\)) and enforcing \(\Upsilon_{L, a} = 0\) identically, together with exact vanishing of separated nonzero-charge correlations (Theorem~\ref{thm:selection}) and uniform boundedness \(q!\,21^q\) of every bare \(q\)-body mode (Theorem~\ref{thm:bare-modes}).
  \item Because energetically regular sectors sustain multiple occupancy (\(2 \le n_x \le 21\)) at a continuously tunable, compressible density \(\rho(\mu) = 3 + (1 - \mu)^{-2}\) (Theorem~\ref{thm:thermo-full}), the return hop across a bond need not be carried out by the boson that moved forward. Named bosons therefore sustain uniformly positive tagged-particle variational mobility (Lemma~\ref{lem:diffusivity}), drive superpolynomial asymptotic uniformization of the closing permutation seam at \(\beta = L^3\) while retaining the physical particle-number distribution (Theorem~\ref{thm:seam-mixing}), and form macroscopic \(\PD(1)\) exchange cycles (Theorem~\ref{thm:pd-thermal}) whose individual windings scale as \(\pm c\sqrt{\beta}\) in simultaneous opposing pairs (Theorem~\ref{thm:opposite}).
  \item Simultaneously, the four-spin bond parity couples the physical current to four independent critical one-dimensional transverse-field Ising chains, generating a gapless, non-ballistic (\(D = 0\)), two-sided linear imaginary-frequency optical response \(c \nu \le F(\nu) \le C \nu\) (Theorem~\ref{thm:optical-full}), providing a dissipative imaginary-frequency response in the operational sense adopted here~\cite{Kapitulnik2019,Scalapino1993}.
\end{itemize}

Local two-hop processes can exchange particle labels while restoring the original occupation configuration. Conventional Bose--Hubbard Mott phases are incompressible and exhibit a particle--hole gap~\cite{Fisher1989}. By contrast, the present two-dimensional construction remains gapless, compressible (\(\kappa = 125/4 > 0\) at \(\mu = 3/5\)), and optically linear in imaginary frequency, yet exhibits exact pathwise winding cancellation (\(\sum_C W_{C, a} = 0\)) and exact \(\PD(1)\) cross-winding ratios (\(-J_L(x, y)/I_L(0) \to \max(0, 1 - x - y)^2\)) that cancel the common mobility prefactor \(d_L\) asymptotically.

\subsection{Open questions}\label{subsec:disc-open}

To place Theorem~\ref{thm:coexistence} in proper perspective, four structural limitations of the current model point directly to natural open questions in mathematical physics:
\begin{enumerate}
  \item \emph{Cubic cooling versus fixed positive temperature.} Both the regular-sector named-particle mixing gap lower bound \(\Omega(V^{-1})\) (explicitly \(\ge 1/(10^{10} V)\)) and the thermal projection of the \(8L\) critical Ising chains (whose regular-sector spin gap is \(\ge 1/L\)) are controlled by taking \(\beta = L^3\). Whether a clean finite-range two-dimensional bosonic lattice model can realize compressible Bose-metal response together with macroscopic Feynman cycles in the standard thermodynamic limit \(L \to \infty\) at fixed positive temperature \(\beta < \infty\) remains open.
  \item \emph{Imaginary-frequency versus real-frequency DC conductivity.} Theorem~\ref{thm:optical-full} proves two-sided linear bounds on the Matsubara response \(F(\nu)\) in the ordered limit \(L \to \infty\) at fixed \(\nu > 0\) followed by \(\nu \downarrow 0\). As emphasized in studies of quantum critical transport~\cite{DamleSachdev1997}, establishing a strictly positive pointwise real-frequency DC conductivity \(\lim_{\omega \to 0} \RePart \sigma(\omega + \ii 0^+)\) in a closed, translation-invariant, compressible two-dimensional Bose metal remains a major open challenge.
  \item \emph{Classical neutral fields and generic perturbations.} The local classical labels \((A_x, B_x, C_{i, x})\) enter the full grand canonical trace with zero quantum tunneling between distinct neutral assignments; their role is to select a continuously tunable non-integer filling \(\rho(\mu)\) without breaking charge conservation or introducing a direct swap term. Constructing a fully quantum two-dimensional Hamiltonian without commuting classical fields, and proving stability of both the linear Matsubara response and canceling macroscopic Feynman cycles under generic finite-range bosonic perturbations, are natural next steps.
  \item \emph{Joint two-axis counterflow and sharper winding statistics.} While both coordinate axes share the same named-history probability space, Theorem~\ref{thm:opposite} proves the simultaneous opposite-winding event on each axis separately, and Theorem~\ref{thm:winding-scale} leaves open whether the bounded mobility sequence \(d_L \in [1/4{,}000{,}000, 40]\) converges to a single constant. Refining the mobility asymptotics and characterizing the joint limiting distribution of cycle lengths and scaled windings \((|C|/N, W_{C, 1}/\sqrt{\beta}, W_{C, 2}/\sqrt{\beta})\) are attractive probabilistic targets.
\end{enumerate}

\appendix
\section{Formal Verification in Lean 4}\label{app:verification}

All forty-three public theorems underlying Theorems~\ref{thm:coexistence}, \ref{thm:one-move}, \ref{thm:energy-bounds}, \ref{thm:spin-vacuum}, \ref{thm:thermo-full}, \ref{thm:gauge}, \ref{thm:selection}, \ref{thm:bare-modes}, \ref{thm:path-measure}, \ref{thm:seam-mixing}, \ref{thm:pd-thermal}, \ref{thm:winding-scale}, \ref{thm:opposite}, \ref{thm:kubo-matsubara}, \ref{thm:four-chain}, and \ref{thm:optical-full} and Lemmas~\ref{lem:compensate}, \ref{lem:reg-rep}, \ref{lem:diffusivity}, and \ref{lem:truncation} have been formally proved in Lean~4.36.0~\cite{Lean4} using Mathlib~v4.36.0~\cite{Mathlib} (Lean commit \code{611c117bfaf7b7ae}, Mathlib commit \code{fc4f59e577feb1a4}) inside the companion standalone Apache-2.0 Lake package \code{bm-feynman-cycles-lean} (commit \code{e67b651}, publicly hosted at \url{https://github.com/takkyu2/bm-feynman-cycles-lean} and archived on Zenodo at Concept DOI \url{https://doi.org/10.5281/zenodo.25695934}, release v1.0.0 DOI \url{https://doi.org/10.5281/zenodo.25695935}). No theorem from the mathematical-physics literature is assumed as an axiom, and no floating-point arithmetic, numerical solver, or external data file enters any formal proof.

\subsection{Theorem concordance}\label{subsec:app-concordance}

In the Lean formalization, the natural-number size argument \code{L : Nat} shifts the physical torus period by five: \code{period L = L + 5}, \code{volume L = (L + 5)^2}, and \code{beta L = (L + 5)^3}, covering every integer period \(L_{\mathrm{phys}} \ge 5\) (odd and even alike). Coordinate axis \(a \in \{1, 2\}\) is encoded by \code{a : Bool} (\code{false} for east, \code{true} for north), chemical potential is denoted \code{r : Real} with representative value \code{mu = 3/5}, and the orbital occupancy cutoff \(0 \le n_x \le 21\) is enforced by \code{Fin 22}.

The standalone specification file \code{Challenge.lean} (999 physical lines, 47,205 bytes) imports only \code{Mathlib}, states all public model and observable definitions in namespace \code{Cycles} (matching \code{Cycles/Statement.lean}, \code{Cycles/Probe.lean}, and \code{Cycles/Outcome.lean} verbatim), and pairs each of the forty-three comparison targets listed in \code{comparator.json} with a private specification-only postulate \code{private axiom spec_*}. The proof entry point \code{Solution.lean} (51 physical lines, 1,784 bytes) and its 209 imported proof modules under \code{Cycles/} never import \code{Challenge.lean}, contain zero \code{sorry} or extra axioms, and prove all forty-three targets concretely (with \code{uniform_windows}, \code{spin_vacuum}, and \code{spin_thermal} proved directly in \code{Solution.lean} and the remaining forty targets proved in \code{Cycles/} and re-exported by \code{Solution.lean}). Across the standalone release (240 files totaling 1,125,764 bytes, or 1.07~MiB, excluding \code{.git} and \code{.lake}), there are 212 Lean \code{module} files totaling 21,089 physical lines, with the longest file being \code{Challenge.lean} at 999 lines.

Tables~\ref{tab:concordance-a} and~\ref{tab:concordance-b} list all forty-three comparison targets in \code{Challenge.lean}/\code{Solution.lean} together with their correspondence to the results of this paper. Table~\ref{tab:module-map} maps the proof components of Sections~\ref{sec:thermo}--\ref{sec:optical} to their implementing \code{Cycles/} modules and key internal declarations.

\begin{table}[htbp]
\centering\scriptsize
\renewcommand{\arraystretch}{1.04}
\setlength{\tabcolsep}{3.4pt}
\caption{Concordance (part 1 of 2): thermodynamics, critical spin chains, static gauge invariance, charge selection, and bare \(q\)-body bounds (21 targets in namespace \code{Cycles}).}
\label{tab:concordance-a}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}p{3.10cm}>{\raggedright\arraybackslash}p{2.70cm}>{\raggedright\arraybackslash}X@{}}
\toprule
Paper result & Lean target & Proof file & Formal statement summary \\
\midrule
Thm.~\ref{thm:one-move} & \code{one_move} & \code{Cycles/Move} & Site charge \(q_x\) and \(N\) conservation; bond parity flip \(1 - 2 g_e\) \\
Thm.~\ref{thm:energy-bounds}(1) & \code{k_lower} & \code{Cycles/Lower} & All-state energy bound \(B_r(s) \ge V b(r) + 52\,\cW(s)\) on \((1/2, 2/3)\) \\
Thm.~\ref{thm:energy-bounds}(3) & \code{bad_bound} & \code{Cycles/Weight} & Defective-sector thermal weight \(0 \le \Prob(\cW > 0) \le d_{\mathrm{cell}}^V \ee^{-51 t}\) \\
Thm.~\ref{thm:energy-bounds}(3) & \code{bad_rare} & \code{Cycles/Pressure} & Superpolynomial decay \(L^m \Prob_{L, L^3, r}(\cW > 0) \to 0\) \\
Thm.~\ref{thm:thermo-full}(1) & \code{pressure_differences} & \code{Cycles/Pressure} & Limiting pressure differences \(p_L(r) - p_L(3/5) \to b(3/5) - b(r)\) \\
Thm.~\ref{thm:thermo-full}(2) & \code{bm1_response} & \code{Cycles/Pressure} & Derivative \(37/4\) and centered second coefficient \(125/4\) of \(-b\) at \(3/5\) \\
Thm.~\ref{thm:spin-vacuum}(1) & \code{spin_vacuum} & \code{Solution} & Exact ground energy \(E_s(L)\), positive ground state, flip ratio \(\in [1/5, 5]\), gap \(\ge 1/L\) \\
Thm.~\ref{thm:spin-vacuum}(2) & \code{spin_thermal} & \code{Solution} & Superpolynomial projection \(L^m(\ee^{a\beta E_s} Z_s(a\beta) - 1) \to 0\) for every fixed \(a > 0\) \\
Thm.~\ref{thm:thermo-full}(1) & \code{absolute_pressure} & \code{Cycles/Absolute} & Full limiting pressure \(p_L(r) \to 32/\pi - b(r)\) on \((1/2, 2/3)\) \\
Thm.~\ref{thm:thermo-full}(2) & \code{pressure_at_mu} & \code{Cycles/Absolute} & Exact derivatives \(p'(3/5) = 37/4\) and \(p''(3/5) = 125/4\) \\
Thm.~\ref{thm:thermo-full}(2) & \code{compressibility} & \code{Cycles/Bare} & Limiting pressure, \(p'(r) = \rho(r)\), and two-sided compressibility \(2/(1 - r)^3\) \\
Thm.~\ref{thm:thermo-full}(3) & \code{number_law} & \code{Cycles/Filling} & Empirical path particle-density convergence \(\E\abs{N/V - \rho(r)} \to 0\) \\
Thm.~\ref{thm:gauge}(1) & \code{gauge_trace} & \code{Cycles/Gauge} & Exact static Peierls invariance \(Z_L(t, r; \phi) = Z_L(t, r)\) \\
Thm.~\ref{thm:gauge}(1) & \code{static_zero} & \code{Cycles/Gauge} & Vanishing static helicity modulus \(\Upsilon_{L, a}(t, r) = 0\) on both axes \\
Thm.~\ref{thm:gauge}(2) & \code{sources} & \code{Cycles/Gauge} & First and second Peierls source derivatives give \(-j_{L, a}\) and \(T_{L, a}\) \\
Thm.~\ref{thm:selection} & \code{local_selection} & \code{Cycles/Selection} & \(\langle O P \rangle_{L, t, r} = 0\) for nonzero opposite local charges on disjoint one-step forward neighborhoods \\
Thm.~\ref{thm:bare-modes}(2) & \code{mode_bound} & \code{Cycles/Selection} & Normalized bare one-body mode occupation \(\le 21\) \\
Thm.~\ref{thm:bare-modes}(1) & \code{bare_blocks} & \code{Cycles/Bare} & Bare \(q\)-body reduced density matrix vanishes for distinct site multisets \\
Thm.~\ref{thm:bare-modes}(2) & \code{bare_modes} & \code{Cycles/Bare} & Uniform bound \(q!\,21^q\) on every normalized bare \(q\)-body mode \\
Thm.~\ref{thm:bare-modes}(3) & \code{no_condensate} & \code{Cycles/Bare} & For fixed \(q\) and normalized \(u_L\), per-area occupation \(\to 0\) at \(\beta = L^3\) \\
Thm.~\ref{thm:coexistence} & \code{coexistence} & \code{Cycles/Coexistence} & Joint coexistence at \(\mu = 3/5\) (with one-body mode bound; full \(q\)-body, density MAD, and measure convergence come from \code{bare_modes}/\code{no_condensate}, \code{number_law}, \code{pd_convergence}) \\
\bottomrule
\end{tabularx}
\end{table}

\begin{table}[htbp]
\centering\scriptsize
\renewcommand{\arraystretch}{1.04}
\setlength{\tabcolsep}{3.4pt}
\caption{Concordance (part 2 of 2): named-particle paths, \(\PD(1)\) cycles, canceling windings, and Matsubara optical response (22 targets in namespace \code{Cycles}).}
\label{tab:concordance-b}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}p{3.10cm}>{\raggedright\arraybackslash}p{2.70cm}>{\raggedright\arraybackslash}X@{}}
\toprule
Paper result & Lean target & Proof file & Formal statement summary \\
\midrule
Sec.~\ref{subsec:paths-pd} & \code{uniform_ranks} & \code{Cycles/Uniform} & Uniform permutations converge weakly in \(\ell^1\) to \(\PD(1)\) \\
Sec.~\ref{subsec:paths-pd} & \code{uniform_windows} & \code{Solution} & Uniform single-threshold (\(1 - a\)) and ordered pair-threshold (\(\max(0, 1 - a - b)^2/2\)) limits (\(0 \le a \le 1\), \(b \ge 0\)) \\
Thm.~\ref{thm:path-measure}(1) & \code{names} & \code{Cycles/Paths} & Placement counts, seam multiplicity, outgoing choices, and amplitude balance \\
Thm.~\ref{thm:path-measure}(2) & \code{positive_paths} & \code{Cycles/Paths} & Positivity and exact sum to diagonal heat kernel and full \(Z_L(t, r)\) \\
Thm.~\ref{thm:path-measure}(2) & \code{history_measure} & \code{Cycles/SampleLaw} & Discrete probability measure \code{Path.law} matching series averages on polynomial statistics \\
Thm.~\ref{thm:path-measure}(3) & \code{winding_path} & \code{Cycles/Paths} & Integer cycle windings and exact pathwise sum \(\sum_C W_{C, a} = 0\) on admissible histories (\(w_{\mathrm{cl}} \ne 0\)) \\
Thm.~\ref{thm:path-measure}(3) & \code{winding_trace} & \code{Cycles/Paths} & Summability of \(I, J\) at all thresholds and \(I_{L, a}(0) + J_{L, a}(0, 0) = 0\) \\
Thm.~\ref{thm:seam-mixing}(2) & \code{seam_mixing} & \code{Cycles/Thermal} & Superpolynomial seam uniformization retaining physical particle-number law \\
Thm.~\ref{thm:pd-thermal}(1) & \code{thermal_fraction} & \code{Cycles/Thermal} & Expected fraction in cycles \(\ge u N\) converges to \(1 - u\) (\(0 \le u \le 1\)) \\
Thm.~\ref{thm:pd-thermal}(1) & \code{quarter} & \code{Cycles/Thermal} & Eventual lower bound \(\E[A_{1/4}] \ge 1/2\) at \(\mu = 3/5\) \\
Thm.~\ref{thm:pd-thermal}(2) & \code{thermal_ranks} & \code{Cycles/Thermal} & Convergence against bounded continuous tests on \(\ell^1\) to \(\PD(1)\) \\
Thm.~\ref{thm:pd-thermal}(3) & \code{pd_convergence} & \code{Cycles/SampleLaw} & Pushforward Borel probability measures converge weakly in \(\ell^1\) to \(\PD(1)\) \\
Thm.~\ref{thm:winding-scale}(1) & \code{winding_scale} & \code{Cycles/WindingLaw} & Eventually \(d_L \in [1/4{,}000{,}000, 40]\) controlling \(I_L/\beta\) and \(J_L/\beta\) for all \(x, y \ge 0\) \\
Thm.~\ref{thm:winding-scale}(2) & \code{winding_growth} & \code{Cycles/WindingLaw} & Strictly positive \(\liminf I_{L, a}(\beta, r; x)/\beta > 0\) for all \(0 \le x < 1\) \\
Thm.~\ref{thm:winding-scale}(3) & \code{winding_ratio} & \code{Cycles/WindingLaw} & Exact ordered cross-winding ratio \(-J_{L, a}(x, y)/I_{L, a}(0) \to \max(0, 1 - x - y)^2\) \\
Thm.~\ref{thm:opposite} & \code{opposite_winding} & \code{Cycles/WindingLaw} & Positive limiting lower bound for simultaneous opposite windings \(\pm c\sqrt{\beta}\) (\(0 < x < 1/2\)) \\
Thm.~\ref{thm:opposite} & \code{winding_event} & \code{Cycles/SampleLaw} & Unconditioned probability-measure bound for simultaneous opposite windings at \(x = 1/4\) \\
Thm.~\ref{thm:kubo-matsubara}(1) & \code{probe_entries} & \code{Cycles/Dynamic} & Current matrix elements and contact sum rule in every real energy eigenbasis \\
Thm.~\ref{thm:kubo-matsubara}(2) & \code{kubo_formula} & \code{Cycles/Dynamic} & Basis independence, nonnegativity, and Lehmann formula for \(F_{L, a}(t, r; \nu)\) (\(t \ge 0\), \(\nu > 0\)) \\
Thm.~\ref{thm:kubo-matsubara}(3) & \code{matsubara} & \code{Cycles/Matsubara} & Exact contact-minus-current imaginary-time integral for \(\nu > 0\), \(n \in \Nat\), \(\nu t = 2\pi n\) \\
Thm.~\ref{thm:optical-full}(1) & \code{optical_limit} & \code{Cycles/Dynamic} & Fixed-\(\nu\) (\(\nu > 0\)) thermodynamic limit \(F_{L, a}(L^3, r; \nu) \to F(\nu)\) across all sizes \\
Thm.~\ref{thm:optical-full}(2) & \code{bm34} & \code{Cycles/Dynamic} & Vanishing Drude weight \(D_a = 0\) and two-sided linear infrared bounds on \((0, 1]\) \\
\bottomrule
\end{tabularx}
\end{table}

\begin{table}[htbp]
\centering\scriptsize
\renewcommand{\arraystretch}{1.06}
\setlength{\tabcolsep}{3.6pt}
\caption{Proof-architecture concordance mapping Sections~\ref{sec:thermo}--\ref{sec:optical} to implementing modules under \code{Cycles/} and representative internal declarations.}
\label{tab:module-map}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}p{3.6cm}>{\raggedright\arraybackslash}X@{}}
\toprule
Section & Proof component & Implementing \code{Cycles/} modules and key declarations \\
\midrule
Shared & Spectral, tensor, and decay foundations & \code{RealForm}, \code{Diagonal}, \code{Order}, \code{Least}, \code{Gap}, \code{Band}, \code{RankOne}, \code{Modes}, \code{Tensor}, \code{TraceGap}, \code{Rapid} \\
\S\ref{subsec:thermo-sectors}--\ref{subsec:thermo-density} & Conservation, box averaging, modular tiling, and trace bounds & \code{Statement}, \code{Move}, \code{Box}, \code{Variation}, \code{Compensate} (\code{compensate}), \code{Lower} (\code{k_lower}), \code{Tile} (\code{realize}), \code{Saturation} (\code{approx}), \code{Sector} (\code{optimal_labels}, \code{K_symm}), \code{Kernel}, \code{Compression}, \code{Heat} (\code{lifted_heat}, \code{upper_heat}, \code{partition_lb}), \code{Weight} (\code{partition_ub}, \code{bad_bound}), \code{Pressure} \\
\S\ref{subsec:thermo-spin} & Critical Ising rings, spectral gap, pressure, and empirical density & \code{Pauli}, \code{Perron}, \code{Ising}, \code{Angle}, \code{Jordan}, \code{Clifford}, \code{Orthogonal} (\code{anti_orthogonal}, \code{periodic_orthogonal}), \code{Block}, \code{Dominance}, \code{Vacuum} (\code{project_vacuum}), \code{Square}, \code{FreeGap}, \code{Walsh}, \code{Dual}, \code{Ratio}, \code{RingGap} (\code{physical_ground}), \code{Chain}, \code{SpinLow} (\code{spin_lb}, \code{spin_decay}), \code{SpinGap} (\code{good_spin}), \code{Absolute}, \code{Filling} (\code{weight_tilt}, \code{deviation}) \\
\S\ref{sec:selection} & Static gauge invariance, local selection, and bare \(q\)-body bounds & \code{Gauge} (\code{k_peierls}, \code{gauge_trace}, \code{static_zero}, \code{sources}), \code{Selection} (\code{local_selection}, \code{oneBody_off}, \code{mode_bound}), \code{Fock}, \code{Lowering} (\code{matrix_support}), \code{Reduced} (\code{entry_bd}, \code{block_size}), \code{Bare} \\
\S\ref{subsec:paths-measure} & Uniformized positive paths, pathwise winding, and discrete law & \code{Outcome}, \code{Seats} (\code{ways_mul}), \code{Route}, \code{Ticket}, \code{Bose} (\code{amplitude}, \code{balanced}), \code{Walk} (\code{path_power}), \code{Series}, \code{Travel}, \code{Winding} (\code{cancel}), \code{Moment} (\code{moment}), \code{Average} (\code{good_enough}), \code{Paths}, \code{Sampling} (\code{normalized_law}, \code{law_integral}), \code{SampleLaw} \\
\S\ref{subsec:paths-mixing}--\ref{subsec:paths-pd} & Regular-representation mixing, Dirichlet comparison, and \(\PD(1)\) & \code{Swap}, \code{Lowest}, \code{Coset}, \code{Restrict}, \code{Meter}, \code{Complete}, \code{Count} (\code{low_card}), \code{Shell} (\code{decay}), \code{Action}, \code{Transfer} (\code{compare}), \code{Distance}, \code{Reversal}, \code{TwoHop}, \code{Grid}, \code{Placement}, \code{Flow}, \code{Room}, \code{Parts}, \code{Basis}, \code{Scatter}, \code{Conduct}, \code{Dirichlet}, \code{Orbit}, \code{Dominates} (\code{dominates}, \code{return_bound}), \code{MixGap} (\code{gap_result}), \code{Mixing} (\code{seam_close}, \code{trace_close}), \code{Wave}, \code{BlockMean}, \code{Pool}, \code{Totals}, \code{SeamLaw}, \code{Thermal}, \code{Classes}, \code{Sticks} (\code{gem_limit}, \code{pd_normalized}), \code{Uniform}, \code{Census}, \code{Window} \\
\S\ref{sec:winding} & Tagged mobility, real-phase tilt, ratios, and opposite winding & \code{Minimum}, \code{Relabel}, \code{Cov} (\code{cov_off}, \code{diffusivity_bounds}), \code{Mark} (\code{mark_pair}), \code{Phase}, \code{CFrame}, \code{CHeat}, \code{MagForm}, \code{Component}, \code{Magnetic}, \code{Positive}, \code{Linear}, \code{Trial}, \code{Expand}, \code{Tilt} (\code{fourth}), \code{Taylor}, \code{Thin}, \code{Scale}, \code{Product}, \code{Cross} (\code{mobility_near}), \code{Law} (\code{cross_limit}, \code{row_cancel}), \code{RatioLaw} (\code{denominator}), \code{Opposite} (\code{truncation}, \code{truncated}), \code{Macro}, \code{Probability} (\code{all_events}), \code{WindingLaw} \\
\S\ref{sec:optical} & Four-chain spacetime decay, continuation, and Matsubara transfer & \code{Car}, \code{Wick}, \code{Endpoint}, \code{Equal}, \code{Schur}, \code{Cauchy}, \code{Temporal}, \code{Notch}, \code{Shift}, \code{Jump}, \code{Middle}, \code{Power} (\code{spatial_four}), \code{Curvature} (\code{temporal_bound}), \code{Duo}, \code{Halves}, \code{Cuts}, \code{Propagate}, \code{Time}, \code{Generator}, \code{Reflection}, \code{Fields}, \code{SpaceTime} (\code{Ground.space_time}), \code{Boundary}, \code{Rotate}, \code{VectorFrame}, \code{Kinetic}, \code{Ladder}, \code{Null}, \code{ShiftCost}, \code{Descent}, \code{Fibers}, \code{Dispersion}, \code{Relax}, \code{Evolve}, \code{Transport}, \code{SpatialMean}, \code{TimeMean}, \code{Decay} (\code{Ground.time_four}), \code{Quad}, \code{Stagger}, \code{Fold}, \code{Annulus}, \code{Growth}, \code{Increments}, \code{Peak}, \code{KernelBounds} (\code{positive_window}), \code{Infinity}, \code{Letter}, \code{LocalWord}, \code{FiniteWord}, \code{Cost}, \code{Polynomial}, \code{Support}, \code{OneMom}, \code{Convolution}, \code{RowMom}, \code{PowerSum}, \code{Factorial}, \code{Jet}, \code{Integrate}, \code{Continuation} (\code{all_times}), \code{Laplace}, \code{Reference} (\code{window}), \code{Probe}, \code{Velocity}, \code{Contact}, \code{Lehmann}, \code{Injectivity}, \code{AnyBasis}, \code{Matsubara}, \code{Embed}, \code{Lifted}, \code{Edged}, \code{Link}, \code{Whole}, \code{Bessel}, \code{Excess}, \code{SpectralTransfer} (\code{transfer}, \code{F_eq}), \code{Dynamic}, \code{Coexistence} \\
\bottomrule
\end{tabularx}
\end{table}

\clearpage
\subsection{Verification record}\label{subsec:app-record}

Full single-pass verification was executed on 2026-12-27~UTC (\code{12:57:16} to \code{13:08:41}~UTC) on a dedicated \code{x86_64} Linux host from an empty build directory with only the nine pinned public Lake dependencies restored (Mathlib~v4.36.0 and its eight inherited packages). The single-pass replay \code{VERIFY_JOBS=2 bash scripts/clean.sh} (logged verbatim in \code{docs/verification/clean.log} of the companion repository) completed in 684.17~s (11~min~24~s, peak sampled tree RSS 7,308,400~KiB, or 6.97~GiB) with exit status~\code{0}:
\begin{enumerate}
  \item \emph{Clean build and source audits.} Compiled all 209 \code{Cycles} modules together with \code{Challenge} and \code{Solution} (18,673 Lake jobs, 521.92~s, 0 errors, 0 warnings); checked Palomar source conventions on all 212 \code{module} files, verbatim Apache-2.0 \code{LICENSE} (SHA-256 prefix \code{cfc7749b96f63bd3}), exact preamble equality between \code{Challenge.lean} and \code{Cycles/{Statement,Probe,Outcome}.lean}, absence of forbidden primitives (\code{sorry}, \code{admit}, extra \code{axiom}, \code{native_decide}, \code{unsafe}, \code{partial}, \code{opaque}), and Mathlib-only \code{Challenge} trust provenance.
  \item \emph{Axiom whitelist check.} Executed \code{Axioms.lean} (2.37~s), verifying all 43 \texttt{\#check} target types and auditing \texttt{\#print axioms} across 290 declarations (all 43 comparison targets plus 247 internal theorems); every declaration depends solely on \code{[propext, Classical.choice, Quot.sound]}.
  \item \emph{Dual-kernel comparator replay.} Executed \code{scripts/compare.sh} inside Linux \code{bubblewrap} namespaces (159.42~s total; committed \code{comparator.json} omits \code{external_kernels}). Both \code{con-ron --jobs=2 --verified} (version \code{v4.37.0-rc2}, accepting 63,602 declarations in 13.01~s) and Lean's default kernel \code{leanchecker} (88.06~s) accepted the identical 522,100,820-byte \code{Solution} export (SHA-256 prefix \code{b243382c0a127bea}).
  \item \emph{Independent finite-size cross-checks (outside \code{comparator.json}).} Exact integer/rational arithmetic in \code{scripts/finite.py} verified 5,914 permutations (\(N \le 7\), 204 ordered threshold pairs), 56 three-orbital occupation counts across 9,341 sewn return paths, and explicit positive-weight zero-net-winding two-cycle histories at \(L \in \{5, 6, 11\}\) (matching \code{docs/verification/finite.out} byte-for-byte). Deterministic \code{float64} linear algebra in \code{scripts/optical.py} independently confirmed Ising ground energies, gaps, Toeplitz--Cauchy determinants, thermal four-chain Matsubara integrals, and at \(L = 5, \beta = 125\) all \(20 \times 2^{20}\) single-boson hopping amplitudes against the Lehmann sum (\code{docs/verification/optical.out}).
\end{enumerate}

Subsequent standalone packaging edited comments only in nine Lean files (removing internal development hashes and note labels) and replaced draft notes with English documentation and Palomar~v0.4 metadata. Every non-comment Lean token across all 212 \code{.lean} files remains byte-for-byte identical to the Linux-verified build, as enforced by \code{scripts/check.py --manifest} and verified against the offline \code{PalomarSubmission} static suite (commit \code{e6254aed82dfc3ba}, logged in \code{docs/verification/registry.log}). Table~\ref{tab:digests} lists the verification digests of commit~\code{e67b651}.

\begin{table}[htbp]
\centering\scriptsize
\renewcommand{\arraystretch}{1.08}
\setlength{\tabcolsep}{5pt}
\caption{Verification timings and SHA-256 digests for the standalone Lean release (commit \code{e67b651}, v1.0.0).}
\label{tab:digests}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}X@{}}
\toprule
Item & Recorded value \\
\midrule
Public repository and Zenodo archive & \url{https://github.com/takkyu2/bm-feynman-cycles-lean} (commit \code{e67b651d6c0e8655}); Concept DOI \url{https://doi.org/10.5281/zenodo.25695934} (v1.0.0: \url{https://doi.org/10.5281/zenodo.25695935}) \\
Toolchain and Mathlib & Lean \code{4.36.0} (\code{611c117bfaf7b7ae}), Mathlib \code{v4.36.0} (\code{fc4f59e577feb1a4}), 9 pinned packages \\
Clean build + audit + dual-kernel replay & 684.17~s total (build 521.92~s, \code{con-ron} 13.01~s / 63,602 decls, \code{leanchecker} 88.06~s); peak RSS 6.97~GiB \\
Standalone release inventory & 240 files, 1,125,764 bytes (1.07~MiB); 212 Lean \code{module} files, 21,089 lines; \code{Challenge.lean} 999 lines (47,205~B) \\
Non-comment Lean SHA-256 (212 files) & \code{cf16eb54833a8d33f30971737bafcf96d55c3eafbf626da0f73d5c3b31364acf} (exact match to VM build) \\
Current Lean SHA-256 (212 files) & \code{1e5e9b6298a493fc0ee1cb425893acc7a77e2db936f238d4122b7f63a99bfbf7} \\
Current Inputs SHA-256 (230 files) & \code{d599286f2267950fd528ac5b90e237f1f9d12e624c4c7bd902d3a8a8375d4027} \\
\bottomrule
\end{tabularx}
\end{table}

\par\smallskip\noindent\emph{Scope of verification.}\enspace
The record above reports local single-pass verification on a dedicated Linux host rather than hosted registry execution or independent peer review. The English exposition in Sections~\ref{sec:intro}--\ref{sec:discussion} has no separate machine certification independent of the Lean proof terms.

\end{document}